\documentclass[11pt]{article}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{tikz,graphicx,verbatim}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Drapeability, contact identities and convex covers of unit arcs}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\hull}{\operatorname{conv}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ellc}{\ell_{\rm c}}
\newcommand{\wc}{\beta_{\rm c}}
\newcommand{\RR}{\mathbb R}
\newcommand{\lineof}[1]{\overleftrightarrow{#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{doi:#1}}}
\definecolor{arc}{RGB}{0,103,98}
\definecolor{aux}{RGB}{168,65,27}
\title{Drapeability, contact identities and convex covers\\of unit arcs}
\author{wearewell124578}
\date{27 December 2026}
\begin{document}
\setlength{\hfuzz}{0.5pt}
\maketitle

\begin{abstract}
The supremum of the minimum widths of non-drapeable unit arcs
is $1/(2+\sec(\pi/12))$. It is approached by three-segment paths
and is not attained. A nonagon of area below $0.225947$ covers this
class. For the convex version of Moser's worm problem we give a
directional inequality on parallel sections, a contact identity
linking boundary length to variation of the tangent, and a uniform
estimate for passing from polygonal to rectifiable paths. If
$\alpha_n$ and $\alpha$ are the minimum covering areas for paths
with at most $n$ segments and for all paths, respectively, then
$\limsup_{n\to\infty} n^2(\alpha/\alpha_n-1)\le\pi^2/6$. We also
solve a constrained extension problem for a family of arcs with two
circular pieces. Its polygonal variants have strictly increasing
minimum areas with an inverse-square deficit.
\end{abstract}

\section*{Overview}
A convex cover is required to contain a congruent copy of each
specified planar path. Translations, rotations and reflections may
be chosen independently for each path. For all paths, or for a
fixed segment budget, requiring length one is equivalent to
allowing length at most one, by scaling and convexity. We use
$\alpha_n$ and $\alpha$ as in the abstract. We can work with
compact convex sets by taking closures, since a planar convex set
with interior and finite area is bounded.

Theorem~\ref{th:main} and the examples below address two conjectures
of Movshovich and Wetzel~\cite{MW}. A trapezoid suffices for their
area separation question. Theorem~\ref{thm:thin} sharpens that
separation using rational certificates. Three further theorems
concern the unrestricted covering problem. They control the
information lost at a finite segment budget, the contact forces at a
minimum, and the chords near two parallel supports
(Theorems~\ref{thm:finite-passage}, \ref{thm:balance}
and~\ref{thm:parallel-caps}).

In Section~\ref{sec:a14} two short paths obstruct extension of a
particular container. We distinguish these verified finite tests
from two computational reports on covering entire classes, for
which the large search trees are not included. None of the main
theorems depends on those reports. Finally we determine the cost
of keeping a prescribed polygon while covering a three-parameter
family of pointed paths (Theorems~\ref{thm:crown-attain}
and~\ref{thm:crown-finite}). Strict growth there concerns the
constrained family. Whether $\alpha_n$ itself increases strictly at
each step is left open.

\begingroup
\setcounter{tocdepth}{1}
\tableofcontents
\endgroup
\clearpage

\section{The width threshold}

An arc is a continuous rectifiable path in $\RR^2$. Write $L(X)$
for its length and $w(X)$ for its minimum projection length over all
lines. We allow repeated points and self-intersections. A \emph{drape}
is a simple convex arc whose endpoints form the base of a rectangle
containing the arc. Here convex means lying on the boundary of its
convex hull. An arc $X$ is \emph{drapeable} if
$X\subseteq\hull Y$ for a drape $Y$ with $L(Y)\le L(X)$.
We follow the terminology of \cite{MWW,MW}. A $Z$-arc is a simple
nonconvex polygonal arc $ABCD$ for which the segments $AD$ and $BC$
intersect. Two-letter expressions such as $AB$ denote distances
when used as scalars.

\begin{theorem}\label{th:main}
Put
\[
  \ellc=2+\sec(\pi/12),\qquad \wc=1/\ellc=0.3294593112\ldots .
\]
Every nonconstant arc with $w(X)/L(X)\ge\wc$ is drapeable. For a
polygonal arc of at most $n$ segments the drape can be chosen with
at most $n$ segments. Conversely, there are non-drapeable $Z$-arcs
with $w(X)/L(X)$ arbitrarily close to $\wc$.
\end{theorem}

Movshovich and Wetzel conjectured that the suprema for $Z$-arcs and
for arbitrary arcs agree \cite[Conjecture~2]{MW}. Theorem~\ref{th:main}
gives this equality. The common value exceeds the one proposed in
\cite[Conjecture~1]{MW}. We start with the examples, which can be
verified independently of the more involved upper bound. The latter
adapts the gap and arch method of Adhikari and Pitman
\cite[Sections~3--4]{AP}. The main estimates use two different
ways of shortening a path while retaining its convex hull or a
larger one.

\section{A finite test for a polygonal hull}

For a compact convex set $Q$ with interior, let
$h_Q(v)=\max_{x\in Q}v\cdot x$. Write $R_\theta$ for counterclockwise
rotation through $\theta$. A drape has an inward unit normal $u$ to
its base, pointing towards the arc.

\begin{lemma}\label{lem:base}
The least length of a drape with prescribed inward normal $u$ and
convex hull containing $Q$ is
\begin{equation}\label{eq:integral}
 D_Q(u)=\int_{-\pi/2}^{\pi/2}h_Q(R_\theta u)\dd\theta+2h_Q(-u).
\end{equation}
The minimum $D(Q)=\min_u D_Q(u)$ is $(\pi+2)$-Lipschitz in the
Hausdorff metric. When $Q$ is a polygon the minimum is achieved with
a base line containing an edge of $Q$.
\end{lemma}

\begin{proof}
Recall the planar perimeter formula $\operatorname{per}(K)=
\int_0^{2\pi}h_K(R_\theta u)\dd\theta$. For polygons this follows by
integrating the total variation of the projection of the boundary
over a half-turn. Each edge contributes twice its length, and each
projection has variation twice its width. Inscribed polygons
approaching the boundary in length and position give the general
case.

Place the origin on a proposed base line $u\cdot x=b$. In these
coordinates the integral of the support function of the drape's hull
over the lower semicircle equals the base length, since the hull lies
in the strip over the base. Subtracting the base from the perimeter
leaves the integral over the upper semicircle. In the original
coordinates this gives a lower bound of
$\int_{-\pi/2}^{\pi/2} h_Q(R_\theta u)\dd\theta-2b$, where
$b\le-h_Q(-u)$. Take equality in this last inequality, project $Q$
orthogonally onto the base line and form the convex hull of $Q$ and
the projected interval. Its upper boundary, including any vertical
end pieces, attains the bound. The Lipschitz assertion now follows
from the uniform support function estimate.

For a polygon, vary the angle of $u$ on an interval with the same
lowest vertex $P_0$. The moving integral in \eqref{eq:integral} has
a continuous first derivative, so $D_Q$ is continuously differentiable
on the interior of that interval. Subdivide where the extreme vertices
$P_-,P_+$ in the direction of the base change. On each subinterval
the length is the constant length of the upper boundary chain between
these vertices plus
\[
 u\cdot(P_-+P_+-2P_0).
\]
The second derivative is the negative of this nonnegative sum of
heights. Concavity therefore holds on the whole interval. A minimum
is achieved at an endpoint, where the lowest face contains an edge.
\end{proof}

The same edge test works for minimum width. When the two support
vertices are fixed, the second angular derivative of the width is
minus the width.

\section{Three segments suffice to approach the threshold}

Take numbers $X,q,v$ and put
\begin{equation}\label{eq:example}
\begin{gathered}
 c=\frac{2vX}{1+v},\qquad p=X-c,\qquad U=\sqrt{1+X^2},\\
 A=(-X-q,0),\quad B=(-X,1),\quad C=(-c,0),\quad D=(-vX,v).
\end{gathered}
\end{equation}
We impose the following sufficient conditions.
\begin{equation}\label{eq:domain}
 0<v\le\tfrac1{10},\qquad 2-\sqrt3\le q<\tfrac12,\qquad
 p>\sqrt3,\qquad qX<1,\qquad 2(1-v)U+v>4.
\end{equation}

\begin{proposition}\label{prop:family}
Under \eqref{eq:domain} the path $ABCD$ is a non-drapeable $Z$-arc
of width one.
\end{proposition}

\begin{proof}
The hull order is $A,C,D,B$ counterclockwise. Indeed, up to positive
factors the four edge vectors in this order are
$(1,0),(p,1),(-X,1),(-q,-1)$, with successively positive determinants.
Thus $AD$ and $BC$ cross, while the path is simple.
We have
\[
 AB=\sqrt{1+q^2},\quad AC=p+q,\quad BD=(1-v)U,\quad
 BC=\sqrt{1+p^2},\quad CD=v\,BC.
\]
For the four possible bases, taking extrema of the dot products with
the edge vectors above gives the following table. Write
$d(A,CD)=\dist(A,\lineof{CD})$.
\begin{center}
\begin{tabular}{@{}ccc@{}}
\toprule
Base direction & Projection extrema & Least length\\
\midrule
$AC$ & $A,D$ & $AB+BD+v$\\
$CD$ & $A,D$ & $AB+BD+d(A,CD)$\\
$DB$ & $D,B$ & $DC+CA+AB$\\
$BA$ & $B,A$ & $BD+DC+CA$\\
\bottomrule
\end{tabular}
\end{center}
For example, $c-vX=vp>0$ orders the last two points horizontally.
For $DB$ the two comparisons at risk are
$(C-D)\cdot(-X,1)=v(Xp-1)>0$ and
$(B-A)\cdot(-X,1)=1-qX>0$.
The lengths in the table follow by tracing the upper boundary and
including the two endpoint heights as in Lemma~\ref{lem:base}.

All four entries exceed $L=AB+BC+CD$. In the first row,
\[
 (BC+CD)^2=(1-v)^2U^2+4v,
\]
so the strict comparison is exactly the last inequality in
\eqref{eq:domain}. The second row costs more than the first since
$d(A,CD)=(p+q)/\sqrt{1+p^2}>1$. This follows from
$\sqrt{1+p^2}-p<2-\sqrt3\le q$, which also gives $AC>BC$ for
the third row. The last row costs more than the third since $BD>AB$.
The edge test proves non-drapeability.

The horizontal base gives width one. The other three bases give
width greater than one by the respective distances
\[
 d(B,CD)=\frac{2p}{\sqrt{1+p^2}},\qquad
 d(A,DB)=\frac{X+q}{U},\qquad
 d(C,BA)=\frac{p+q}{\sqrt{1+q^2}} .
\]
Here $X>p>\sqrt3$ and $q\ge 2-\sqrt3$. This proves the claim.
\end{proof}

Now take $X=\sqrt3+\varepsilon$, $q=2-\sqrt3$ and $v=\varepsilon^2$.
As $\varepsilon$ decreases to zero through positive values,
$p=\sqrt3+\varepsilon+O(\varepsilon^2)$ and
$U=2+\sqrt3\,\varepsilon/2+O(\varepsilon^2)$. Thus
\eqref{eq:domain} holds for all sufficiently small $\varepsilon$ and
$L\to2+\sqrt{1+(2-\sqrt3)^2}=\ellc$.

\subsection*{A rational example and the projection issue}

Choosing $X=1733/1000$, $q=271/1000$ and $v=1/5000$ in
\eqref{eq:example} gives four rational points satisfying
\eqref{eq:domain}. Direct squaring gives
\[
 3.03669184278<L<3.03669184279,\qquad 1/L>0.32930572 .
\]
For instance these bounds follow by replacing each
$\sqrt{r}$ in $\sqrt{1+q^2}+(1+v)\sqrt{1+p^2}$ by
$10^{-14}\lfloor\sqrt{\lfloor 10^{28}r\rfloor}\rfloor$ and this
quantity plus $10^{-14}$ as lower and upper bounds.
The proposed value in \cite[Section~3.4, Conjecture~1]{MW} is
$1/(2+\sqrt{1+Q_0^2})$, where $Q_0=\cot\alpha_\infty$ solves
\[
 \sqrt{1+Q_0^2}-Q_0+2-\sqrt3=(\sqrt3+Q_0)/2.
\]
The left side decreases and the right side increases. Substitution
bounds the root between $0.296$ and $0.297$, giving a proposed value
below $0.329$.

The same example satisfies the sufficient inequality (15) of
\cite[Theorem~3]{MW}. To compare the statements explicitly, take
$\alpha=\angle BAC,\ \omega=\angle BCA,\ \theta=\angle CBD$ and
$\beta=\angle CDB$. All four angles are acute and
$\sigma=\omega-\theta=\arctan(1/X)>0$.
The left side of (15) is
$\tan(\alpha/2)+\tan(\omega/2)=AB+BC-AC>1.032$.
The right side is bounded above by
$\sin(\alpha+\sigma)/\sin\alpha=(X+q)/U<1.002$.
The difficulty with the resulting candidate $\mu ACD$ is that the
orthogonal projection $\mu$ of $A$ onto $\lineof{BD}$ lies strictly
between $B$ and $D$. A drape standing on $\mu D$ cannot contain $B$
in its convex hull. Figure~\ref{fig:foot} illustrates the projection.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=4cm,y=4cm,thick,line cap=round]
  \coordinate (A) at (-2.5,0);
  \coordinate (B) at (-2.2,1);
  \coordinate (C) at (-0.4,0);
  \coordinate (D) at (-0.22,0.1);
  \coordinate (F) at (-2.071918,0.941781);
  \fill[arc!5] (A)--(B)--(D)--(C)--cycle;
  \draw[aux,densely dashed] (A)--(C) (B)--(D) (A)--(F);
  \draw[arc,line width=1.2pt] (A)--(B)--(C)--(D);
  \draw[aux,thin] (F) ++(-0.0124,-0.0273)--++(0.0273,-0.0124)
    --++(0.0124,0.0273);
  \foreach \v/\pos in {A/below left,B/above left,C/below,D/right}
    \fill[arc] (\v) circle (1.4pt) node[\pos,black] {$\v$};
  \fill[aux] (F) circle (1.5pt) node[above right] {$\mu$};
\end{tikzpicture}
\caption{Projection onto the opposite hull edge. For visibility
the drawing uses $X=2.2$, $q=0.3$, $v=0.1$ from the same family.
The solid path is traversed in the order $A,B,C,D$.}
\label{fig:foot}
\end{figure}

\section{A shortest polygonal path containing a prescribed hull}

Let $X$ be a noncollinear polygonal path of at most $n$ segments.
Minimize length among polygonal paths $P$ with at most $n$ segments
and $\hull P\supseteq X$. A minimizer exists. Indeed, we may restrict
the length to $L(X)$ and every vertex then lies within $L(X)$ of a
fixed point of $X$. Allowing coincident vertices gives a compact
problem, since the support inequalities pass to limits.

Keep only the hull vertices in order of first visit and join them
directly. This operation preserves the hull and cannot increase
length. We may therefore take a minimizing path $P=v_0\ldots v_N$
visiting each hull vertex exactly once. It has no crossing edges,
since uncrossing two edges and reversing the intervening subpath
would strictly shorten it. Every prefix is a cyclic interval in
the hull boundary order. Indeed, otherwise two vertices of the
prefix alternate with two of the complementary suffix. The two
connecting paths in a convex disk must then intersect, by planar
separation.

The first and last edges are hull edges. At either endpoint the
interior angle of the hull is at most $\pi/2$. In fact, if $AC$ is
the first edge and $AD$ the other incident hull edge, an obtuse
angle $CAD$ allows us to replace $A$ by the foot of $C$ on
$\lineof{AD}$. The old $A$ is between the foot and $D$, so the hull
still contains $X$ and the length drops. If $P$ omits just one hull
edge it is therefore a drape.

Call an omitted hull edge a \emph{gap}. We record the discrete
version of the high arch argument in \cite{AP}.

\begin{lemma}\label{lem:high}
There is a gap $C_1C_2=v_iv_j$ with $i<j$ for which some vertex $T$
at maximum distance from $\lineof{C_1C_2}$ occurs between visits
$i$ and $j$.
\end{lemma}

\begin{proof}
Start with the gap incident to $v_0$. Maintain the property that a
farthest vertex occurs at time $i$ or later. Orient the current gap
horizontally, with $C_1$ on the left and the hull above it.
If there is no farthest vertex in $[i,j]$, one occurs after $j$.
Just before $v_j$ is visited the prefix interval has endpoints
$C_1$ and $B=v_{j-1}$. Indeed $C_1$ is adjacent to the unvisited
$v_j$, and $B$ was most recently added. Since $j<N$, the other
neighbor $D$ of $B$ towards the unvisited vertices is visited after
$j$, so $BD$ is another gap.

The clockwise boundary order is
$C_1,\ldots,B,D,\ldots,C_2$. Height is unimodal along this chain,
as horizontal lines cut a convex body in intervals. Since a later
vertex is strictly higher than $B$, we have $y_D>y_B$. The inward
height from the new gap is $f(Z)=\det(Z-B,D-B)/BD$. Hence
\[
 f(C_2)-f(C_1)=C_1C_2\,(y_D-y_B)/BD>0 .
\]
Along the other boundary chain from $B$ via $C_1,C_2$ to $D$, the
function $f$ is unimodal. It takes a maximum at $C_2$ or between
$C_2$ and $D$, at a visit time at least $j$. Thus $BD$ retains the
required property, with strictly larger initial index $j-1>i$.
The process must stop.
\end{proof}

Fix this gap and vertex $T$. Its height $h$ is at least
$w(P)\ge w(X)$. Scale by $1/h$ for the next two sections, so that
the maximum height is one. The notation $P[U,V]$ refers to the
part of $P$ between the indicated visits.

\section{What it costs to continue past the gap}

Suppose that $j<N$. As in the lemma, let $B=v_{j-1}$ and let $D$
be its unvisited hull neighbor. The vertices after $C_2$ in the
path are exactly those of the clockwise boundary chain from $D$
to $C_2$, excluding $C_2$. By unimodality and the choice of $T$,
$y_B\ge y_D>0$.

First suppose $y_B>y_D$. The line $BD$ meets the horizontal base
line to the right of $C_2$ since $C_2$ lies strictly on its inward
side. Put this intersection $E$ at the origin and write
\[
 C_2=(-c,0),\quad B=l(-a,t),\quad D=m(-a,t),\qquad
 l>m>0,\quad c,t>0,\quad a^2+t^2=1.
\]
Set $r=BC_2$. The entire tail from $B$ can be replaced by $BE$.
Indeed $C_2\in[C_1,E]$ and the other tail vertices lie in the
triangle $BC_2E$, by the two supporting lines and the separating
chord $BC_2$. By minimality, projection onto $(-a,t)$ and the
distance of $C_2$ from $\lineof{BD}$,
\begin{equation}\label{eq:coarse}
 l\ge r+C_2D>(l-ca)+ct.
\end{equation}
In particular $a>t>0$.

\subsection*{A replacement along the boundary}

Take the rightmost vertex $R$ of the clockwise chain from $D$ to
$C_2$, breaking ties by smaller height. From $D$ to $R$ the
$x$-coordinates are nondecreasing and the $y$-coordinates are
nonincreasing. Indeed the clockwise direction of travel starts at $BD$ pointing
right and down, and turns towards the downward vertical. Let $U$ be the boundary
length from $D$ to $R$, and let $S$ be the vertical projection of $R$
on the base line.

Replace the tail starting at $B$ by $BD$, the boundary from $D$
to $R$, and $RS$. For $R=C_2$ omit the last segment. Otherwise
the omitted $C_2$ pays for the extra endpoint $S$, so the segment
budget is respected. We have $C_2\in[C_1,S]$, and the omitted
boundary from $R$ to $C_2$ lies in the triangle $RC_2S$, by the
chord $RC_2$, the base and the right support. Hence the replacement
is feasible.

In the old tail the distance traveled from $C_2$ to the first visited
vertex of the $D$-to-$R$ chain is at least $y_R$. From then on, at
least $U$ is needed to visit all vertices of that chain. To see this,
first shortcut other vertices. In a coordinatewise monotone list of
points, cutting between any two successive points makes their edge
the unique shortest edge across the cut. Every other crossing vector
has at least one extra nonzero increment in the same closed quadrant.
Hence every minimum spanning tree uses the successive edges, by
exchanging a crossing edge if necessary. The length of any visiting
path is at least that of this tree.

Comparison with the replacement now gives
\[
 r+y_R+U\le l-m+U+y_R,\qquad m\le l-r<ca .
\]
Consequently $x_D=-ma>-c=x_{C_2}$. This also excludes $R=C_2$.
The first vertex reached has horizontal coordinate at least $x_D$
and height at least $y_R$. The cost of reaching it from $C_2$ is
therefore at least $C_2D-(y_D-y_R)$, by comparison with the point
$(x_D,y_R)$. Substituting this improved estimate gives
\begin{equation}\label{eq:refined}
 r+C_2D\le l-m+mt.
\end{equation}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=4.3cm,y=4.3cm,thick,line join=round]
  \coordinate (B) at (-2.16,0.72);
  \coordinate (D) at (-0.36,0.12);
  \coordinate (C) at (-0.51,0);
  \coordinate (R) at (-0.32,0.05);
  \coordinate (S) at (-0.32,0);
  \coordinate (E) at (0,0);
  \coordinate (V) at (-0.404,0.012);
  \fill[arc!6] (B)--(D)--(R)--(V)--(C)--cycle;
  \draw[black!50,thin] (-2.35,0)--(E) (D)--(E) (C)--(V)--(R);
  \draw[arc,line width=1.05pt] (B)--(C)--(V)--(R)--(D);
  \draw[aux,dashed,line width=1.05pt] (B)--(D)--(R)--(S);
  \foreach \v/\pos in {B/above,D/above right,R/right,S/below,E/below}
    \fill (\v) circle (1.2pt) node[\pos] {$\v$};
  \fill (C) circle (1.2pt) node[below left] {$C_2$};
  \node at (-1.32,0.53) {$l-m$};
  \node at (-1.36,0.28) {$r$};
\end{tikzpicture}
\caption{The tail replacement, with $C_1$ off the page to the left.
The dashed route ends at $S$. In general the old route may visit
the vertices after $C_2$ in a different order.}
\label{fig:tail}
\end{figure}

\subsection*{The angular restriction}

Reflect $B$ across the base line. The triangle inequality and
\eqref{eq:refined} give
\[
 \sqrt{(l-m)^2+4lmt^2}\le r+C_2D\le l-m+mt.
\]
Squaring yields $(4l-m)t\le2(l-m)$ and thus
\[
 0<t<\tfrac12,\qquad u=m/l\le u_0=\frac{2-4t}{2-t}.
\]
Since $u_0<1-2t^2$, the function $\sqrt{(1-u)^2+4ut^2}$
decreases up to $u_0$. Evaluation there gives
\begin{equation}\label{eq:tail}
 r+C_2D\ge lt(5-4t)/(2-t)=y_B M(t),
 \qquad M(t)=\frac{5-4t}{2-t}>2 .
\end{equation}
Write $T=(-x,1)$. The support $BD$ implies
$x=a/t+\delta$ for $\delta\ge0$. Projecting $T-B$ onto $(-a,t)$
and using $1/t\ge M(t)$, we conclude
\begin{equation}\label{eq:oneend}
 L(P[T,v_N])\ge (1-y_B)/t+a\delta+y_BM(t)
 \ge M(t)+a\delta>2 .
\end{equation}

\subsection*{The horizontal case}

If $y_B=y_D$, then $BD$ is a top edge, $T=B$ and $y_B=y_D=1$.
Write $b=BD$. The same replacement through $R$ works because
$BD$ points horizontally right. It first gives $r\le b$, whence
$x_{C_2}<x_D$, and then $r+C_2D\le b+1$. Reflection gives
$\sqrt{b^2+4}\le b+1$, so $b\ge3/2$ and the length from $B$ to
the end is at least $5/2$.

\section{The second replacement and sharpness of the bound}

If $i>0$ and $j<N$, applying the preceding estimates in both
traversal directions gives $L(P)>4$ in our normalization.
If $i=0$ and $j=N$, the endpoints are adjacent on the hull, so the
prefix property forces the entire path to follow the other boundary
chain. It is a drape. Otherwise reverse the traversal if necessary
to have $C_1=v_0$ and $j<N$. In the horizontal case the total length
is at least $1+5/2$. It remains to analyze $y_B>y_D$.

Write $g=C_1C_2$. Let $T'$ be the perpendicular projection of $T$
onto $\lineof{BD}$. Then $TT'=t\delta$. Start a new path at $T'$,
go to $T$, follow $P$ backwards to $C_1$, take the gap $C_1C_2$
and retain the original path after $C_2$. When $T=B$ the first
segment vanishes. Otherwise the omitted part from $T$ to $B$ has
at least one segment, which pays for $T'T$.

To check containment, note that $C_1$ to $B$ follows the boundary
because the other neighbor $C_2$ of $C_1$ has not yet been visited.
Use $(-a,t)$ and $(-t,-a)$ as the new horizontal and vertical axes.
Along the clockwise boundary from $T$ via $B$ to $D$ the old tangent
angles lie between $-\arcsin t$ and zero. Thus the new horizontal
coordinate strictly decreases. The new height is nonnegative by
support at $BD$ and lies below the chord $TD$ by convexity. Hence
the omitted vertices belong to the triangle $TT'D$, and $D$ is
retained. Minimality now gives
\[
 TC_2\le L(P[T,C_2])\le g+t\delta.
\]
Write $q=x_T-x_{C_1}=g-x+c$, $\varphi=\arcsin t$ and
$F(z)=\sqrt{1+z^2}-z$. Since $F$ is decreasing and convex with
$F'(a/t)=a-1$, we obtain
\begin{equation}\label{eq:q}
 q\ge F(x-c)-t\delta
   \ge \tan(\varphi/2)-(1-a+t)\delta .
\end{equation}
Use the tangent line to $\sqrt{1+q^2}$ at $q=\tan(\varphi/2)$
and \eqref{eq:oneend} to get
\begin{align}
 L(P)&\ge\sqrt{1+q^2}+M(t)+a\delta \notag\\
 &\ge\sec(\varphi/2)+M(t)
       +[a-\sin(\varphi/2)(1-a+t)]\delta . \label{eq:sum}
\end{align}
The bracket is uniformly positive since $a>\sqrt3/2$ and
$t<1/2$. On this interval the derivative of $\sec(\varphi/2)$
with respect to $t$ is
$\sec(\varphi/2)\tan(\varphi/2)/(2a)<1/5$, whereas
$M'(t)=-3/(2-t)^2\le-3/4$. Thus \eqref{eq:sum} is strictly greater
than its limiting lower bound at $t=1/2$, namely $\ellc$.

Returning to the original scale, if the minimizer is not a drape then
\[
 L(X)\ge L(P)>\ellc h\ge\ellc w(X).
\]
This proves the polygonal assertion, including its segment count.

\section{Rectifiable paths and nonattainment}

Take piecewise linear interpolants $X_k$ at finite sets of parameters,
converging uniformly to $X$ with $L(X_k)\to L(X)$.
The widths converge and the convex hulls converge in Hausdorff
distance. If $X$ is non-drapeable, then
$D(\hull X)>L(X)$ by Lemma~\ref{lem:base}. Thus $X_k$ is
non-drapeable for all sufficiently large $k$. The polygonal bound
implies $L(X)\ge\ellc w(X)$.

Suppose equality holds for such an $X$. For the corresponding
minimal paths $P_k$ let $h_k$ be the heights of the selected gaps.
Since $w(X_k)\le h_k<L(X_k)/\ellc$, we have $h_k\to w(X)>0$
and $L(P_k)/h_k\to\ellc$. The bounds $4$ and $7/2$ exclude the
two-ended and horizontal cases for large $k$. Normalize to height
one as before, suppressing the index $k$. The strict decrease in
\eqref{eq:sum} and the positive coefficient of $\delta$ force
$t\to1/2$ and $\delta\to0$. Equations \eqref{eq:q}
and \eqref{eq:sum} then give $q\to2-\sqrt3$. Since $x$ in the
coordinates $T=(-x,1)$ tends to $\sqrt3$, strict decrease of $F$
in \eqref{eq:q} forces $c\to0$.

Thus $C_1,T,C_2$ approach $(-2,0),(-\sqrt3,1),(0,0)$.
Their two successive chord lengths already sum to $\ellc$ in the
limit. The excess lengths of both subpaths and the length after
$C_2$ tend to zero. Each subpath lies in the ellipse with foci its
endpoints and major axis equal to its length, so its distance from
its chord tends uniformly to zero. The enclosing hulls converge
to the triangle formed by the three limiting points. The two
nonhorizontal sides form a drape of length $\ellc$.

The normalizing similarities have a convergent subsequence since
$h_k$ stays bounded away from zero, the original hulls are bounded,
and the normalized images of $T$ stay bounded. Pulling back the
limiting triangle gives a drape of length $L(X)$ whose hull
contains the original path. This contradiction proves
nonattainment and completes the proof of Theorem~\ref{th:main}.

\section{A trapezoid for non-drapeable arcs}

Let $\alpha_{\rm nd}$ and $\alpha$ denote the infima of the areas of
convex covers of non-drapeable unit arcs and of all unit arcs,
respectively. Each arc may be moved independently by a Euclidean
isometry. The next result answers Question~4 of
\cite[Section~5.4]{MW} affirmatively.

\begin{theorem}
Every non-drapeable arc of length at most one fits in the trapezoid
\[
 K=\{(x,y): 0\le y\le 0.33,\quad |x|+1.2y\le 0.557\}.
\]
Consequently $\alpha_{\rm nd}\le 0.23694<0.239\le\alpha$.
\end{theorem}

\begin{proof}
First take a non-drapeable polygonal arc $X$ and its minimizing path
$P$ as above. Use the gap $C_1C_2$ and highest vertex $T$ of
Lemma~\ref{lem:high}, keeping the original scale. Since $P$ cannot be
a drape, the height estimate gives $0\le y\le h=y_T<L(P)/\ellc<0.33$.
At least one end of the path extends past the gap. By reversing the
path and reflecting horizontally if needed, assume there is a tail
after $C_2$.

Put $s=1.2$. Consider placing $P$ with vertical coordinate either
$y$ or $h-y$. The respective conditions for a horizontal translate
to fit in $K$ are $F_+\le 1.114$ or $F_-\le 1.114$, where
\[
 \begin{aligned}
 F_+&=\max_P(x+sy)+\max_P(-x+sy),\\
 F_-&=\max_P(x-sy)+\max_P(-x-sy)+2sh.
 \end{aligned}
\]
Indeed, these compare the lower and upper limits on the translation
imposed by the two sloping sides.

Both right supports, maximizing $x\pm sy$, can be chosen at or after
$C_2$. To see this, recall that the clockwise hull edge $BD$ points
at an angle in $(-\pi/6,0]$ by the angular restriction proved above.
Its outward normal therefore has angle greater than $\pi/3$.
Proceeding clockwise to the base edge $C_2C_1$, the outward normals
turn down to $-\pi/2$, passing both angles $\pm\arctan s$. The
vertices from $D$ to $C_2$ are all visited at or after $C_2$.
If there is a tail before $C_1$, symmetry puts both left supports
at or before $C_1$. Otherwise the endpoint angle gives $x\ge x_{C_1}$,
so $-x-sy$ is maximized at $C_1$. A maximizer $U$ of $-x+sy$ lies
on the clockwise boundary from $C_1$ to $T$, which $P$ follows
in order.

We bound $G=0.7F_++0.3F_-$ by splitting the path at these contacts.
Start by evaluating the right and left supports at $C_2$ and $C_1$.
This gives
\[
 x_{C_2}-x_{C_1}+0.72h
 =(1,0.23)\cdot(T-C_1)+(1,-0.49)\cdot(C_2-T).
\]
If $C_1$ is the initial point, moving the upper left support to $U$
adds $(-0.7,0.84)\cdot(U-C_1)$. Thus the coefficient on $C_1$ to
$U$ becomes $(0.3,1.07)$, with $(1,0.23)$ retained from $U$ to $T$.

On the right tail the two corrections are dot products of
$(0.7,0.84)$ and $(0.3,-0.36)$ with the displacements from $C_2$
to their respective supports. Up to the first contact their sum
gives coefficient $(1,0.48)$. Between the contacts only the
coefficient of the later contact remains. The left tail, when
present, gives the same list with the horizontal signs reversed
when traversed backwards from $C_1$. Coincident contacts simply
give zero displacements.

The largest squared norm in these lists is $1+0.49^2=1.2401$.
Bounding each displacement by its subpath length yields
\[
 \min(F_+,F_-)\le G\le\sqrt{1.2401}\,L(P)<1.114.
\]
Thus one placement works for $P$ and hence for $X\subseteq\hull P$.
For a rectifiable non-drapeable arc the inscribed interpolants above
are eventually non-drapeable and have length at most one. Their
placing isometries have a convergent subsequence by compactness of
the orthogonal group and boundedness of the translations. The limit
places the arc in the closed trapezoid.

Finally, $|K|=0.33(1.114-1.2\cdot0.33)=0.23694$. The lower bound
$0.239\le\alpha$ is Keller's \cite[Theorem~1.1]{Keller}.
\end{proof}

\section{A nine-sided cover for non-drapeable arcs}\label{sec:thin}

The trapezoid argument allows several slopes on either side.
For the two steepest right faces the first contact can occur before
the path reaches $C_2$. In that case the length remaining after
contact already controls the relevant support.

\begin{theorem}\label{thm:thin}
Set $H=0.32946$. Every non-drapeable rectifiable arc of length at most
one fits in the nonagon
\[
 K_9=\{(x,y):0\le y\le H,\quad x+b_i y\le a_i,\quad
            -x+g_j y\le d_j\text{ for all }i,j\},
\]
where the entries below are exact decimals.
\begin{center}
\begin{tabular}{crr@{\qquad}crr}
\toprule
$i$ & $b_i$ & $a_i$ & $j$ & $g_j$ & $d_j$\\
\midrule
$1$ & $1.314101$ & $1.075627$ & $1$ & $0.954546$ & $0$\\
$2$ & $1.702090$ & $1.159829$ & $2$ & $1.15$ & $0.04627$\\
$3$ & $2$ & $1.23540$ & $3$ & $1.237356$ & $0.069430$\\
$4$ & $2.635878$ & $1.409649$ & & &\\
\bottomrule
\end{tabular}
\end{center}
Consequently
\[
 \alpha_{\rm nd}\le |K_9|=0.22594600493840267\ldots<0.225947 .
\]
\end{theorem}

\begin{proof}
Take first a non-drapeable polygonal path $X$ and the minimizing
path $P$ from the previous sections, so $X\subseteq\hull P$ and
$L(P)\le L(X)\le1$. Use the gap $C_1C_2$ and vertex $T$ of
Lemma~\ref{lem:high}, in the original scale. As in the trapezoid
proof, assume there is a tail after $C_2$. Write $V=v_N$ for the
terminal vertex and $\ell(U,Z)=L(P[U,Z])$ for subpath length.
Then
\[
 0\le y\le h=y_T<L(P)/\ellc\le1/\ellc<H,\qquad
 \ell(T,V)\ge2h .
\]
The latter estimate is \eqref{eq:oneend} after rescaling, or follows
from the horizontal case. We use both placements with vertical
coordinates $y$ and $h-y$.

\smallskip\noindent\emph{The possible contacts.}
If there is also a tail before $C_1$, reversing the traversal gives
the same length estimate on the other side of $T$. Thus $h\le1/4$.
For $i=3,4$ the table gives
\[
 a_i-b_i y\ge a_2-b_2 y\qquad(0\le y\le1/4)
\]
by comparison at $1/4$ and the ordering of the slopes. Hence only
the first two right faces are needed for either placement. Their
slopes, and all three left slopes, are less than $\sqrt3$.
The normal-angle argument for the trapezoid then places both right
contacts at or after $C_2$ and both left contacts at or before $C_1$,
for any choice of one face on each side in each placement.

Suppose now that $C_1$ is the initial vertex. The path follows the
clockwise boundary from $C_1$ to $B$, goes to $C_2$, and visits the
remaining vertices of the boundary chain from $D$ to $C_2$.
For any $c>0$ the normal of $x-cy$ has angle $-\arctan c$, between
$-\pi/2$ and the outward normal angle of $BD$. Thus a maximizer
can be taken at or after $C_2$. For $f>0$ the maximum of $-x-fy$
is attained at $C_1$, by the endpoint angle bound.

A maximizer of $x+b_i y$ can be found on the clockwise boundary from
$T$ to $C_2$, since its normal angle is in $(0,\pi/2)$. For $i=1,2$
one can again choose a vertex at or after $C_2$, because the outward
normal angle of $BD$ exceeds $\pi/3$. For $i=3,4$ we must also
consider a maximizer $Q$ on the chain from $T$ to $B$. For each $j$
choose a maximizer $U$ of $-x+g_j y$ on the chain from $C_1$ to $T$.
Such a choice follows by turning the normal from the leftward
horizontal at $C_1$ to the upward vertical at $T$. The visit order,
allowing ties, is
\[
 C_1,\ U,\ T,\ Q,\ B,\ C_2,\ V .
\]
By \eqref{eq:tail}, $\ell(B,V)\ge2y_B$. From $Q$ to $B$ the edge
directions lie between $-\pi/6$ and zero. Hence
$\ell(Q,B)\ge2(y_Q-y_B)$. If $BD$ is horizontal, $Q=T=B$
and the horizontal case gives the same bound on $\ell(B,V)$.
In either case $\ell(Q,V)\ge2y_Q$. We obtain
\begin{equation}\label{eq:thin-early}
 \begin{aligned}
 \max_P(x+b_i y)+\max_P(-x+g_j y)
 &=g_j y_U+x_Q-x_U+b_i y_Q\\
 &\le g_j\ell(C_1,U)+\ell(U,Q)+\tfrac{b_i}{2}\ell(Q,V)\\
 &\le\max\{g_j,1,b_i/2\}L(P)\le a_i+d_j .
 \end{aligned}
\end{equation}
The final comparison uses just the six pairs $i=3,4$, $j=1,2,3$.
Thus any violating pair in the upright placement admits a right
contact on the tail starting at $C_2$.

\smallskip\noindent\emph{Combining the two placements.}
At a fixed vertical placement the right faces give upper bounds on
the horizontal translation, and the left faces give lower bounds.
If neither placement works, some lower bound exceeds some upper
bound in each placement. Thus there are two pairs of faces with
\[
 \begin{aligned}
 F^+_{b,g}&=\max_P(x+by)+\max_P(-x+gy)>A,\\
 F^-_{c,f}&=\max_P(x-cy)+\max_P(-x-fy)+(c+f)h>A',
 \end{aligned}
\]
where $(b,g,A)=(b_i,g_j,a_i+d_j)$ and
$(c,f,A')=(b_k,g_l,a_k+d_l)$. In the two-tail case we choose
$i,k\le2$. In the one-tail case \eqref{eq:thin-early} excludes
any early right contact for a violating upright pair.

For a weight $0<\lambda<1$ put
\[
 v=1-\lambda,\quad E=v(c+f),\quad W=\lambda g+E,\quad
 k_0=\max\left\{\frac E2,\frac{W^2+v^2-1}{2W}\right\}.
\]
To evaluate $G=\lambda F^+_{b,g}+vF^-_{c,f}$, first use the contacts
$C_1,C_2$ for both pairs. This gives $x_{C_2}-x_{C_1}+Eh$, with
\[
 Eh=(E-k_0)(y_T-y_{C_1})-k_0(y_{C_2}-y_T).
\]
With just the right tail, the actual upright left contact $U$
contributes the correction $(-\lambda,\lambda g)\cdot(U-C_1)$.
The successive displacement coefficients for
$C_1$ to $U$, $U$ to $T$, and $T$ to $C_2$ are therefore
\[
 (v,W-k_0),\qquad (1,E-k_0),\qquad (1,-k_0).
\]
With two tails the central part uses just the last two coefficients
on $C_1$ to $T$ and $T$ to $C_2$.

On the right tail, the corrections from $C_2$ to the two right
contacts have coefficients $(\lambda,\lambda b)$ and $(v,-vc)$.
Up to the first contact they add to $(1,\lambda b-vc)$. Between
the contacts only the coefficient of the later one remains. For a
left tail, traverse backwards from $C_1$, reverse the horizontal
coordinate, and replace $(b,c)$ by $(g,f)$. These rules also allow
coincident contacts.

Take $M^2$ to be the maximum of the following nine quantities.
\[
 \begin{gathered}
 v^2+(W-k_0)^2,\qquad 1+(E-k_0)^2,\qquad 1+k_0^2,\\
 1+(\lambda r-vs)^2,\qquad
 \lambda^2(1+r^2),\qquad v^2(1+s^2)
 \quad\bigl((r,s)=(b,c),(g,f)\bigr).
 \end{gathered}
\]
The subpaths used in this decomposition have disjoint interiors
in the parameter interval. Each displacement is bounded in norm by
its subpath length, so $G\le M L(P)\le M$.

The accompanying \texttt{anc/CheckThin.py} gives a $12$ by $12$
matrix of rational weights, with denominator $10^6$. Rows index the
upright pair and columns the inverted pair, each ordered first by
right index and then by left index. For each of the $144$ choices
the script verifies by exact rational arithmetic that
\[
 0<\lambda<1,\qquad (\lambda A+vA')^2-M^2>10^{-5}.
\]
Since both thresholds are positive, the two strict violations would
give $G>\lambda A+vA'>M$, a contradiction. One placement therefore
works for $P$ and, by convexity, for $X$.

\smallskip\noindent\emph{Area and passage to rectifiable paths.}
For either list of slope and intercept pairs $(r_i,t_i)_{i=1}^m$
in the table, put $z_0=0$, $z_m=H$ and
$z_i=(t_{i+1}-t_i)/(r_{i+1}-r_i)$ for $1\le i<m$.
These levels increase strictly on both sides, and every right-left
pair has positive horizontal separation at $H$. The horizontal
width is the sum of the two lower envelopes of $t_i-r_i y$.
Each envelope contributes
\[
 \sum_{i=1}^m(z_i-z_{i-1})
 \left[t_i-\tfrac12r_i(z_i+z_{i-1})\right]
\]
to the area. The same script checks the ordering and separations
and evaluates the sum exactly, giving
\[
 |K_9|=
 \frac{632910424974543062700333988655725294033}
      {2801157848075636090258297500000000000000}.
\]
Finally, by Lemma~\ref{lem:base} and the interpolation argument above,
inscribed polygonal approximants to any non-drapeable rectifiable
arc are eventually non-drapeable and have length at most that of the
arc. A convergent subsequence of their placing isometries puts the
limit in the closed nonagon.
\end{proof}

\section{Uniform passage from polygons to all paths}\label{sec:finite-passage}

For a compact convex body $K$ with interior let $\rho_n(K)$ be the
least factor by which to dilate $K$ to accommodate every planar
polygonal path of length at most one with at most $n$ segments.
Write $\rho_\infty(K)$ for the analogous factor for all rectifiable
paths of length at most one. Let $\alpha_n$ and $\alpha$ be the
corresponding infima of covering areas. Each path has its own rigid
motion. The results of this section hold both with and without
reflections, provided the convention is consistent.

\begin{theorem}\label{thm:finite-passage}
For $n\ge26502$ let $x_n=\pi/(2(n-26500))$. Then
\begin{equation}\label{eq:finite-passage}
 \rho_n(K)\ge x_n\cot x_n\,\rho_\infty(K),\qquad
 \alpha_n\le\alpha\le
 \left(\frac{\tan x_n}{x_n}\right)^2\alpha_n .
\end{equation}
In particular
\[
 \limsup_{n\to\infty} n^2\sup_K
 \left(1-\frac{\rho_n(K)}{\rho_\infty(K)}\right)
 \le\frac{\pi^2}{12},\qquad
 \limsup_{n\to\infty} n^2
 \left(\frac{\alpha}{\alpha_n}-1\right)\le\frac{\pi^2}{6}.
\]
For all $n\ge2$ one also has
\begin{equation}\label{eq:finite-small}
 1-\frac{\rho_n(K)}{\rho_\infty(K)}
 \le\frac{3.4903125}{n^2-1.6653125}.
\end{equation}
\end{theorem}

\subsection{A uniform variation bound}

Write $r$ for the inradius of $K$, and suppress $K$ in $\rho_n$.
First, any convex body containing a unit segment and an equilateral
triangle of side $1/2$ has inradius greater than $1/5.65$. Its
diameter is at least one and its minimum width at least
$w_2=\sqrt{3}/4$. The unit outward normals of support lines tangent
to a largest inscribed disk have zero in their convex hull. Otherwise
strict separation gives a displacement of the center increasing the
distances to all these lines. The improvement persists on a
neighborhood of their normals, and compactness gives uniform slack
elsewhere, contradicting maximality. By the planar Carath\'eodory
theorem either two such lines bound a parallel strip or three bound
a triangle circumscribed about this disk. In the strip case the
radius is at least $w_2/2$. In the triangle case put the longest side
on the horizontal axis from $0$ to $d$, with opposite vertex at
height $h$. Then $d\ge1$ and $h\ge w_2$. The abscissa of the opposite
vertex is in
\[
 [d-\sqrt{d^2-h^2},\sqrt{d^2-h^2}].
\]
The sum of the other side lengths is convex in this abscissa and
hence at most $d(1+c(h/d))$, where
$c(z)=\sqrt{2-2\sqrt{1-z^2}}$. The radius is at least
$h/(2+c(h/d))$. For $h\ge0.6$ the perimeter bound $3d$ already
gives radius at least $0.2$. Otherwise $c$ and $z/(2+c(z))$ are
increasing on $[0,0.6]$, as follows by differentiating
$c(z)=2\sin(\arcsin(z)/2)$. The radius is therefore at least
$w_2/(2+c(w_2))>1/5.65$.

For a fixed path let its cost be the least dilation of $K$ in which
it fits. The minimum is achieved by compactness of the allowed
orthogonal group and boundedness of translations at bounded scales.
The cost depends only on the convex hull and is $1/r$-Lipschitz
in Hausdorff distance between hulls. Indeed, with an incenter at
the origin, $aK+\epsilon\mathbb D\subseteq(a+\epsilon/r)K$ for
the closed unit disk $\mathbb D$. Fix $m\ge n\ge2$. With the initial
point fixed at zero and repeated vertices allowed, the paths with
$m$ steps and length at most one form a compact parameter space.
The maximum cost $\rho_m$ is attained by a path $P$ of length one
by homogeneity. No shorter path of at most $m$ segments can have
a hull containing $P$, since scaling it to length one would increase
the cost beyond $\rho_m$. Inscribed polygonal approximations to
each rectifiable path give $\rho_m\uparrow\rho_\infty$ as
$m\to\infty$.

In the collinear case a unit segment already suffices to attain
$\rho_m$. Otherwise connect the hull vertices in order of first
visit. This cannot increase length and preserves the hull, so we
may take the resulting path as $P$. It has no crossings: uncrossing
two crossing segments and reversing the intervening subpath would
strictly shorten it. Each prefix forms a cyclic interval of hull
vertices. Otherwise two prefix vertices alternate with two remaining
vertices on the boundary, forcing the disjoint prefix and remaining
subpath to intersect by planar separation. In particular the first
and last edges are hull edges. The two endpoint angles of the hull
are at most $\pi/2$. If the first step $AB$ makes an obtuse angle
with the other incident hull edge $AC$, move $A$ to the foot of
$B$ on the line $AC$. The original $A$ lies between the new endpoint
and $C$, so the hull still contains $P$ and the length decreases.
The final endpoint is similar.

Let $e_1,\ldots,e_l$ be the successive unit step directions of $P$.
Put $V=\sum_{i<l}|e_{i+1}-e_i|$. We claim
\begin{equation}\label{eq:finite-var}
 2+V\le\frac1{r\rho_m}<5.65 .
\end{equation}
Move each vertex by $\epsilon$ in the direction of the negative
gradient of length with respect to that vertex, leaving a vertex
with zero gradient fixed. The endpoint gradient norms are one,
and the interior gradient norms are the successive direction
differences. The new length is $1-(2+V)\epsilon+o(\epsilon)$ and
the hull has moved at most $\epsilon$. The cost of the new path
is at least $\rho_m-\epsilon/r$ and at most its length times
$\rho_m$. This proves the first inequality. The body $\rho_m K$
contains a unit segment and an equilateral triangle of side $1/2$
by the two-step test, proving the second.

We will use a chord estimate. On a subpath of length $h$ with
total variation $v$ of the unit directions strictly inside it,
the error of replacing the path by linear interpolation along its
chord is at most $hv/4$. At arclength $s$ the error vector equals
$s(h-s)/h$ times the difference of the average directions before
and after $s$, whose norm is at most $v$.

\subsection{Counting changes of boundary chain}

Place the endpoints at $(0,0),(d,0)$. The endpoint angle bound
puts the hull $Q$ in the strip $0\le x\le d$, since the ray towards
the opposite endpoint belongs to each endpoint cone. Its upper and
lower chains from left to right are nondecreasing in $x$. The prefix
property, together with the final endpoint remaining unvisited,
means that interior vertices on each of these chains are visited
in their boundary order, interlaced arbitrarily between chains.
Label each interior vertex by its chain. Call a step between
different labels a crossing step, and let $M$ count them.

Let $w>0$ be the minimum width of $Q$. Choose the vertical sign
so that the upper chain reaches height $F\ge w/2$. By the triangle
spanned by a highest point and the two endpoints, every upper-chain
vertex satisfies
\[
 y\ge F\min(x,d-x)/d.
\]
Let $g$ count the crossing steps with $|e_y|\ge0.4w$.
The vertical components of the crossing directions alternate in
sign. Sample the direction sequence only at those crossings,
including the ones with smaller vertical component. The summed
absolute differences of these vertical components count each
interior magnitude twice and each end magnitude once. Consequently
\[
 2(g-1)\,0.4w\le V .
\]
This also holds if there is at most one crossing.

For a remaining crossing step of length $a$, if its upper endpoint
has $x\le d/2$, then $wx/(2d)\le y<0.4aw$, so $x<0.8a$ since
$d\le1$. Its horizontal displacement in absolute value is greater
than $a\sqrt{0.84}$, using $w\le1$. Thus the lower endpoint is
to its right. In the other half the lower endpoint is to its left.
Two consecutive small-vertical-component steps in the crossing
subsequence with upper endpoints in the same half have opposite
horizontal signs and use at least $2\sqrt{0.84}$ of direction
variation. Since $V<3.65<4\sqrt{0.84}$ there is at most one such
adjacent pair. The upper endpoints progress monotonically from
left to right, so at most one adjacent pair changes half. Removing
the $g$ counted steps leaves at most $g+1$ runs and at most two
adjacencies within them. Hence
\begin{equation}\label{eq:finite-cross}
 M\le2g+3<\frac{3.65}{0.4w}+5 .
\end{equation}

\subsection{An outer approximation by shifted angular grids}

Keep all $M$ crossing steps. The remaining runs form at most
$M+1$ convex boundary chains, because consecutive vertices of
one label are adjacent on that chain and the first and last steps
are hull edges. Within each run the directions have a monotone
angular lift, say of span $\Theta_i$. All interior turns of these
runs are distinct exterior angles of $Q$. The two endpoint exterior
angles are each at least $\pi/2$, whence
$\sum_i\Theta_i\le\pi$.

Take $0<\delta<\pi$ and translate a grid of spacing $\delta$ on
the angle line by a phase uniform on $[0,\delta)$. We may exclude
the finitely many phases putting a direction on a grid line. In
each occupied cell of one chain, let $u,v$ be the unit vectors
at the ends of the grid cell, in the order of turning. Write each
step there as $a_j u+b_j v$ with nonnegative coefficients. Replace
the steps by $(\sum_j a_j)u$ followed by $(\sum_j b_j)v$. This
preserves the endpoints and the new hull contains the old subpath.
Indeed, in the $u,v$ coordinates the ratios $b_j/a_j$ are
nondecreasing, so every old vertex lies in the triangle with vertices
$(0,0),(\sum a_j,0),(\sum a_j,\sum b_j)$.

The new directions are monotone on each chain, so repeated
directions can be merged. There are at most
$\lfloor\Theta_i/\delta\rfloor+1$ grid directions inside its angular
interval and at most two further grid directions bracketing it.
The total number of steps is at most
\begin{equation}\label{eq:finite-count}
 \pi/\delta+4M+3 .
\end{equation}
For a step making angle $z$ with the first end of its cell, the
length multiplier is $(\sin z+\sin(\delta-z))/\sin\delta$.
The variable $z$ is uniform on $[0,\delta]$, so the expected
multiplier is $B(\delta)=2\tan(\delta/2)/\delta$. Linearity of
expectation and the unchanged crossing steps give a phase of total
length at most $B(\delta)$. Thus if \eqref{eq:finite-count} is at
most $n$, hull containment and normalization yield
\begin{equation}\label{eq:finite-grid}
 \rho_n/\rho_m\ge (\delta/2)\cot(\delta/2).
\end{equation}

\subsection{A weighted inner approximation for thin hulls}

Rotate the coordinates so that the vertical span of $Q$ is $w$.
For $\epsilon>0$, put
\[
 f(\theta)=\epsilon+|\sin\theta|,\qquad
 A=\int_{\partial Q} f(\theta)\,ds,\qquad
 J=\int_0^{2\pi}\frac{d\theta}{f(\theta)}
\]
with $\theta$ the boundary tangent angle. The perimeter of $Q$
is at most two: close $P$ by its endpoint chord, and use the
fact that in each direction the variation of projection of this
closed path is at least twice its width. Integrating over a half
turn compares its length with the perimeter of $Q$, for which
equality holds. Since the vertical boundary variation is $2w$,
we obtain $A\le2(\epsilon+w)$.

Traverse $\partial Q$ counterclockwise starting inside an edge.
Give it two measures, each of mass one. The first is
$f(\theta)\,ds/A$. The second assigns each corner the integral
of $1/f$ over its exterior turning interval divided by $J$.
Use the generalized inverse of their summed cumulative mass to
cut at the multiples of $2/k$, allowing coincident cuts. Identify
the starting and ending points. On each open piece the unnormalized
weighted length $a$ and unnormalized weighted turning $b$ satisfy
$a/A+b/J\le2/k$, since atoms at either endpoint are excluded.

Over the full interval of tangent angles of this piece, including
the intermediate angles at its interior corners, the oscillation
of $\log f$ is at most $b$, since $|f'|\le1$ almost everywhere.
The product of ordinary length and total turning is therefore at most
\[
 \frac{a}{\min f}\,b\max f\le e^{2J/k}\frac{AJ}{k^2}.
\]
Variation of the unit directions does not exceed total turning.
The chord estimate gives a polygon on at most $k$ boundary nodes
of Hausdorff error at most $e^{2J/k}AJ/(4k^2)$ from $Q$. Indeed
the error holds on the boundary and hence throughout its convex
hull by convexity of the parallel neighborhood of the node hull.

Some nodes need not belong to $P$. Replace each node inside a hull
edge by the two endpoints of that edge. This yields at most $2k$
vertices of $P$. Joining them in order of visit gives length at
most one, and the new hull contains the node hull and lies inside
$Q$. With $k=\lfloor(n+1)/2\rfloor$, this path uses at most
$2k-1\le n$ steps. The cost estimate and
\eqref{eq:finite-var} give
\begin{equation}\label{eq:finite-thin}
 1-\rho_n/\rho_m
 \le\frac{e^{2J/k}AJ}{4r\rho_m k^2}
 \le\frac{11.30(\epsilon+w)J e^{4J/n}}{n^2}.
\end{equation}

\subsection{Combining the two estimates}

Choose $w_0,\epsilon>0$ and an integer
$D\ge4(3.65/(0.4w_0)+5)+3$. For $n\ge D+2$ put
$x=\pi/(2(n-D))$. If $w\ge w_0$, use
\eqref{eq:finite-cross}--\eqref{eq:finite-grid} with $\delta=2x$.
Otherwise use \eqref{eq:finite-thin}. Letting $m\to\infty$ gives
\[
 1-\rho_n/\rho_\infty\le
 \max\left\{1-x\cot x,\frac{11.30(\epsilon+w_0)J e^{4J/n}}{n^2}\right\}.
\]
Take $w_0=0.0016$, $\epsilon=0.0002$, $D=26500$.
The required lower bound for $D$ is $22835.5$. By the tangent
half-angle substitution,
\[
 J=\frac{4}{\sqrt{1-\epsilon^2}}
       \log\frac{1+\sqrt{1-\epsilon^2}}{\epsilon}<37.
\]
For $n\ge26502$ the numerator of the second term is less than
$11.30\cdot0.0018\cdot37\cdot1.006<0.76$. The first term is at
least $x^2/3\ge\pi^2/(12n^2)$, as one sees by differentiating
$\sin x-x\cos x-x^2\sin x/3$.
This proves the dilation estimate in \eqref{eq:finite-passage}.
Dilating each $n$-segment cover by $\tan x/x$ yields the area
estimate upon taking infima. The two asymptotic claims follow by
Taylor expansion.

For an individual body one can also project $P$ onto the midline
of its narrowest strip. The projected segment has length at most
one, giving $w\ge2r(\rho_m-\rho_1)$ by the Lipschitz bound.
When $\rho_\infty>\rho_1$ this provides a positive width estimate
for large $m$. When equality holds all dilation factors coincide.

\subsection{A finite bound from equal interpolation errors}

We finish by proving \eqref{eq:finite-small}. Parametrize $P$ by
arclength. For a partition into $n$ lengths $h_i\ge0$ summing to one,
let $\delta_i$ be the maximum error on the $i$th piece of linear
interpolation between its endpoints at the same normalized time.
These errors are continuous in the point $h$ of the standard
simplex, with error zero for a vanishing length. A partition exists
with all errors equal. If some partition has all errors zero this
is clear. Otherwise $F_i(h)=\delta_i/\sum_j\delta_j$ gives a
continuous face-preserving map. With $b=(1/n,\ldots,1/n)$, apply
Brouwer's theorem to the nearest-point projection onto the simplex
of $h+b-F(h)$. At a fixed point
$(b-F(h))\cdot(y-h)\le0$ for every point $y$ of the simplex.
Thus positive coordinates of $h$ occur only where $b-F(h)$ is
maximal. A zero coordinate would make that maximum $1/n$, forcing
$F$ to vanish at all positive coordinates too. Hence $h$ is interior
and $F(h)=b$.

Let the common error be $\delta$. If zero, $\rho_n=\rho_m$.
Otherwise all $h_i>0$. With $v_i$ the variations of the unit
directions strictly inside the pieces, the chord estimate gives
\[
 2n\sqrt\delta\le\sum_i\sqrt{h_i v_i}\le\sqrt V,
 \qquad\delta\le\frac{3.65}{4n^2}.
\]
For a piece of length $h_i$ with chord vector $q$, take an error
vector $e$ of length $\delta$ at a fraction $u\in(0,1)$ of the
piece. The displacements $uq+e,(1-u)q-e$ have norms at most
$uh_i,(1-u)h_i$. Squaring, dividing respectively by $u,1-u$ and
adding gives
\[
 |q|^2+\frac{\delta^2}{u(1-u)}\le h_i^2,\qquad
 h_i-|q|\ge 2\delta^2/h_i .
\]
Thus the interpolating path has length at most $1-2n^2\delta^2$.
Its cost is at least $\rho_m-\delta/r$. Writing $a=\rho_n/\rho_m$
and using \eqref{eq:finite-var}, we find
\[
 1-a\le 5.65\delta-2an^2\delta^2.
\]
The right side is increasing up to $3.65/(4n^2)$ since $a\le1$.
Substitution gives
$(n^2-1.6653125)(1-a)\le3.4903125$.
Letting $m\to\infty$ completes the proof. In particular, for $n\ge3$,
\[
 \alpha\le\left(\frac{n^2-1.6653125}{n^2-5.155625}\right)^2
 \alpha_n .
\]

\section{A contact identity at a minimum-area cover}\label{sec:balance}

The same distribution must account for both the boundary lengths of
a minimizing cover and the changes of tangent of some of its hardest
arcs. We prove this for all rectifiable paths and for each finite
segment budget $n\ge2$.

Let $K$ be a minimum-area convex cover with the origin in its
interior, $A=|K|$ and $P=\operatorname{per}(K)$. Such minimizers
exist. A segment and a two-edge path through an equilateral triangle
of side $1/2$ force diameter at least one and minimum width at least
$\sqrt3/4$. Triangles on a diameter give
$A\ge\operatorname{diam}(K)w(K)/2$. A minimizing sequence is therefore
bounded after translation. Hausdorff selection and compactness of
the placing isometries for each fixed path give the assertion.
Write $S_K$ for boundary length transported to the unit circle by the
outer normal, defined at almost every boundary point. For polygons,
a side of length $l$ contributes mass $l$ at its normal.

Use the compact space $\mathcal X$ of $1$-Lipschitz paths
$X:[0,1]\to\RR^2$ starting at zero. In the finite case use instead
the compact space of such paths with a marked partition into $n$
affine pieces, allowing repeated knots. Equip the paths with uniform
convergence, together with convergence of knots when marked.
Call a path \emph{tight} if the least dilation of $K$ in which it
can be placed is one. Such paths have length one by rescaling, hence
speed one almost everywhere. A contact configuration consists of
a tight path, a placement $OX+z\subset K$ with $O$ orthogonal and
three triples $(s_i,u_i,p_i)$, with $s_i\in[0,1]$, $\|u_i\|=1$,
$p_i\ge0$, satisfying
\[
 \sum_i p_i u_i=0,\qquad \sum_i p_i h_K(u_i)=1,\qquad
 p_i\big(h_K(u_i)-u_i\cdot(OX(s_i)+z)\big)=0 .
\]
Zero weights permit two contacts. In the finite case take all
$s_i$ at knots. Configurations form a compact space. Indeed the
weights are bounded by the reciprocal of a centered inradius, and
the least dilation is continuous by the same inradius estimate.

\begin{theorem}\label{thm:balance}
There is a probability law on contact configurations such that
\begin{align}
 \mathbb E\sum_i p_i\delta_{u_i}&=\frac{S_K}{2A},\label{eq:bal-surface}\\
 \mathbb E\left[\sum_i p_i O^{\mathsf T}u_i\delta_{s_i}
                       \ \middle|\ X\right]&=-D\widetilde{X'}
                      \quad\hbox{almost surely}.\label{eq:bal-path}
\end{align}
Here the tangent is extended by zero outside $[0,1]$, $D$ is
distributional differentiation and conditioning includes the marked
partition when present. In particular, if $V(X')$ denotes the total
variation of the tangent on the open interval, then
\begin{equation}\label{eq:bal-var}
             2+\mathbb E V(X')\le \frac{P}{2A}.
\end{equation}
For a polygonal path $V(X')$ is the sum of the norms of the jumps
between consecutive unit directions, ignoring zero length pieces.
\end{theorem}

\begin{proof}
We use the planar mixed-area inequality and integral formula
\cite{Schneider}, in the form
\[
  2\sqrt{|K|\,|L|}\le \int h_L\,dS_K,\qquad
  \int h_K\,dS_K=2A .
\]
For a continuous vector field $W(X,t)$ define
\[
 B_X(s)=\int_0^s W(X,t)\dd t,\qquad
 c_X=\int_0^1 X'(t)\cdot W(X,t)\dd t .
\]
These functions are continuous in their displayed parameters.
For $c_X$ this follows by uniform approximation in time by step
functions, since the integral of $X'$ on any interval is an endpoint
difference. Put
\[
 G(W)=\sum_i p_i u_i\cdot O B_X(s_i)-c_X
\]
on configurations. We seek a law satisfying
\eqref{eq:bal-surface} and $\mathbb E G(W)=0$ for every $W$.

If none exists, there are a continuous real function $f$ on the
circle and a field $W$ with
\begin{equation}\label{eq:bal-separate}
 \int f\,dS_K<0,\qquad \sum_i p_i f(u_i)+G(W)>0
                 \quad\text{on all configurations}.
\end{equation}
Indeed the attainable moment vectors form a compact convex set
as the image of the probability measures on the compact configuration
space. By compactness failure of the moment equations occurs for
finitely many continuous tests already. Separate in finite dimension,
combine the tests by linearity, orient the strict inequality, and
subtract an appropriate multiple of $h_K$ from $f$ to put zero
between the two sides. If the space is empty simply use $f=-h_K$.

For small $\epsilon>0$ let
\[
 L_\epsilon=\{y:u\cdot y\le h_K(u)+\epsilon f(u)
                         \text{ for all unit }u\}.
\]
It contains a disk and has area strictly below $A$ by the mixed-area
inequality. Thus some $X=X_\epsilon$ cannot be placed in $L_\epsilon$.
Perturb the path to $Y=X+\epsilon B_X$, using linear interpolation
of these perturbed knot values in the finite case. The triangle
inequality on each interpolated interval and
\[
 |v+\epsilon w|\le 1+\epsilon v\cdot w+
            \epsilon^2|w|^2/2\qquad (|v|\le1)
\]
give $L(Y)\le 1+\epsilon c_X+C\epsilon^2=:q$ with uniform $C$.
Choose $O$ and $z$ placing $OY+z$ in $qK$. This uses just the
covering property and reparametrization by length.

With this same $O$ no translation places $OX$ in $L_\epsilon$.
The translation half-planes admit an infeasible subsystem
of at most three by Helly's theorem. For the infinite system
first include the four coordinate directions at time zero to
bound translations and use compactness. The elementary alternative
for linear inequalities gives nonnegative weights, normalized as
above, with
\[
 \sum_i p_i u_i=0,\quad \sum_i p_i h_K(u_i)=1,\quad
 \sum_i p_i u_i\cdot OX(s_i)>1+\epsilon\sum_i p_i f(u_i).
\]
In the finite case we need test only knots. Adding the displacement
term and using the placement of $Y$ gives
\[
 \sum_i p_i f(u_i)+\sum_i p_i u_i\cdot O B_X(s_i)-c_X<C\epsilon .
\]
Pass to a subsequence as $\epsilon\downarrow0$. The limit path
fits in $K$ with the limiting placement. It is tight, since any
placement in a fixed smaller dilate would also work eventually for
the approximating paths in $L_\epsilon$, by the uniform positive
support margin. The weighted sum in the preceding infeasibility
inequality converges to one, so every positive-weight contact is
active. This gives a configuration contradicting
\eqref{eq:bal-separate}.

Finally test the moment identity with
$W(X,t)=a(X)\varphi'(t)$ for arbitrary continuous $a$ and smooth
vector function $\varphi$. Balance removes the term $\varphi(0)$.
Conditioning on $X$ gives \eqref{eq:bal-path}, first for a countable
dense set in $C^1$ and hence for all such tests. In particular the
extended tangent has a finite measure derivative. Its endpoint
jumps have norm one each, since its interior one-sided traces are
limits of unit vectors. Take total variations, use the triangle
inequality for the conditional average, and integrate. The resulting
upper bound $\mathbb E\sum_i p_i$ is $P/(2A)$ by
\eqref{eq:bal-surface}.
\end{proof}

One consequence useful for ruling out proposed minimizers is that
there must be a tight path with $V(X')\le P/(2A)-2$. There is also
a directional test. If a set of normals with positive $S_K$-measure
cannot participate with positive weight in any balanced two- or
three-contact configuration of a tight path, $K$ is not a minimizer.
In particular this test applies to each individual side of a polygon.
Both tests are necessary conditions and do not certify coverage.

\section{A directional inequality for parallel sections}\label{sec:parallel-sections}

Fix any pair of parallel supporting lines of a compact convex set $K$.
Take the lines to be $y=0$ and $y=R$. Write $W(t)$ for the length of
the chord of $K$ at $y=R-t$, including the actual faces at $t=0,R$.
This is a continuous concave function on $[0,R]$, with integral
$A=|K|$. All the inequalities below apply separately in every
direction. They require no prescribed inner polygon.

\begin{theorem}\label{thm:parallel-caps}
Let $R_*=0.44218453$ and $c_*=3.1717394$. If $K$ covers every
rectifiable unit arc and $R\le R_*$, then
\begin{equation}\label{eq:parallel-caps}
  \min\{W(t),W(R-t)\}\ge c_*t \qquad(0\le t\le 0.04729).
\end{equation}
In particular each cap of depth $0.04729$ has area at least
$0.00354655$. If $K$ only covers all unit polygonal paths of at most
$2m+3$ segments, $m\ge1$, and $R\le R_*$, then
\[
  \min\{W(t),W(R-t)\}\ge(c_*-0.04/m^2)t\qquad(0\le t\le0.0392).
\]
\end{theorem}

At a vertex where the two incident sides are $x=-\gamma t$ and
$x=\beta t$ in coordinates measured from that vertex, the first
conclusion gives $\beta+\gamma\ge c_*$. The individual slopes need
not have the same sign.

\subsection{The transform of chord length}

Consider the shear-invariant function
\[
 F(S)=\max_{0\le t\le R}\{W(t)-St\}.
\]
A horizontal shear preserves $F$, although it need not preserve
universality. In terms of the support function $h_K$ one has
\[
 F(S)+SR=\inf_{\beta+\gamma=S}
       \{h_K(1,\beta)+h_K(-1,\gamma)\}.
\]
Indeed, using the endpoints of a common chord gives one inequality.
For the converse, the right abscissa $f(y)$ and the negative left
abscissa $g(y)$ are concave. At a maximum of $f(y)+g(y)+Sy$ one
can split $-S$ into two supporting slopes, one for each function.
This follows from the intervals of one-sided derivatives, using
the corresponding rays at either endpoint. At an endpoint an infinite
inward derivative could only be positive, precluding a maximum there.
The two slopes $-\beta,-\gamma$ give equality.

For $2.55\le S\le3.75$, put
\[
 X=\frac{S^2-4}{S^2+4},\qquad Y=\frac{4S}{S^2+4},\qquad
 b=\arccos X,\qquad a=\arccos(X/2),\qquad\delta=a-b.
\]
Write $D_\infty=\delta$ and $D_m=2m\tan(\delta/(2m))$ for positive
integers $m$. Define
\[
 E_{r,m}(S)=\frac{S^2+4}{8}(1-2rD_m)-rS,\qquad E_r=E_{r,\infty}.
\]

\begin{theorem}\label{thm:parallel-transform}
Let $m$ be a positive integer or $\infty$. Suppose $K$ covers all
unit polygonal paths with at most $2m+3$ segments when $m$ is finite,
or all rectifiable unit arcs when $m=\infty$. Then, for
$r=\max\{R,0.438\}$ and every $2.55\le S\le3.75$,
\begin{equation}\label{eq:parallel-transform}
 \min\{F(S),F(-S)-SR\}\ \ge\ \max\{0,E_{r,m}(S)\}.
\end{equation}
\end{theorem}

\begin{proof}
Put $H=(1-2rD_m)/(2Y)$. Since $E_{r,m}(S)=S(H-r)$, we may suppose
$H>r$. Choose $\rho>r$ sufficiently close to $r$ that
$H_\rho=(1-2\rho D_m)/(2Y)>\rho$. Calculate first in units of $\rho$,
writing $h=H_\rho/\rho$. Put
\[
 d=1/\sin a,\qquad u=d/2+S(h-1)/2,\qquad
 x=d-Y+uX,\qquad y=X+uY.
\]
Use a symmetric arc with a horizontal bridge, with points
\[
 A_1=(0,0),\quad B_1=(x,y),\quad C_1=(d-x,y),\quad D_1=(d,0).
\]
From $A_1$ travel a distance $d\cos a$ at angle $a$. Follow the
unit circle centered at $D_1$ clockwise until the tangent angle
decreases to $b$. Continue straight for length $u$ to $B_1$, traverse
$B_1C_1$, and reflect the first arm in the perpendicular bisector
of $A_1D_1$ to complete the path in reverse order. For finite $m$,
replace the two tangent segments and intervening arc of each arm by
$m+1$ segments tangent at equally spaced angles from $a$ to $b$.
The initial and final lengths increase by $\tan(\delta/(2m))$;
each intermediate segment has twice that length. The resulting
convex hull contains the original arc, since each small circular arc
is in the triangle of its chord and the two end tangents. Directly,
\[
 d-2x+Sy=Sh,\qquad
 2(d\cos a+u+D_m)+d-2x=2Yh+2D_m=1/\rho.
\]
Thus the path has unit length on restoring the scale $\rho$.

Write $\tau=b-2\arctan(d/2)$. We use the following inequalities,
verified below:
\begin{align}
 &0<\tau<\pi/2,\qquad 0<x<d/2,\qquad x\ge y\tan(\tau/2),\notag\\
 &y\cos\tau>(d-x)\sin\tau,\qquad Sy>d,\label{eq:parallel-geom}\\
 &\frac{dy}{x\sin\tau+y\cos\tau}
     + S(y\cos\tau-x\sin\tau)\ge Sh.\label{eq:parallel-inverted}
\end{align}
Reflection adds no orientations by symmetry. Reduce rotations to
$w,-w,\pi+w,\pi-w$ for $0\le w\le\pi/2$. The four vertical spans
coincide. If $w\ge a$, the endpoints have vertical separation
$d\sin w\ge1$. For $b\le w\le a$ a radius from an endpoint to the
opposite circular arc is vertical. For $\tau\le w\le b$ the
projection of $C_1-A_1$ after rotation by $w$ gives span at least
\[
 \cos(b-w)+u\sin(b-w)\ge1,
 \qquad\text{since }\tan((b-w)/2)\le d/2\le u .
\]
All these orientations have span at least $\rho>R$ after rescaling.

Assume $0\le w\le\tau$ and set
$U=x\sin w+y\cos w$, $V=y\cos w-x\sin w$. After rotation by $w$,
$A_1$ is lowest and $C_1$ highest on the auxiliary circular path.
Equation~\eqref{eq:parallel-geom} gives $U\ge y$ and
$U>d\sin w$. The horizontal chord from $B_1$ to the segment
$C_1D_1$ has length $(d-2x)y/V\ge d-2x$, by taking a determinant.
Its height above $A_1$ is $U$. Thus its length plus $S$ times its
height is at least $Sh$.

For rotation by $\pi+w$ take the horizontal chord from $D_1$ to
the segment $A_1B_1$. Its length is $dy/U$ and its height above
the lowest point is $V$. The derivative of $dy/U+SV$ is
\[
 -dy(x\cos w-y\sin w)/U^2-S(x\cos w+y\sin w)\le0,
\]
since $dy/U^2\le d/y<S$. Equation~\eqref{eq:parallel-inverted}
now applies. The other two cases follow by left-right reflection.

Every admissible placement therefore provides a horizontal chord in
$K$ with length plus $S$ times its height above the bottom supporting
line at least $SH_\rho$. This remains true for the polygonal version
by convex hull containment. Letting $\rho\downarrow r$ in
$F(S)+SR\ge SH_\rho$ proves the first bound. Interchanging top and
bottom proves the second.
\end{proof}

\subsection{One-variable enclosures}

For completeness we detail the computer-assisted inequalities.
The accompanying \texttt{anc/CheckGlobal16.py} uses Python integers
and rational arithmetic only. It encloses all operations outwards
at multiples of $10^{-25}$ and uses integer square roots.

Let $u_0=d/2$, and write $x_0,y_0$ for $x,y$ evaluated at $u_0$.
Since $\rho>0.438$,
\[
 1<h<\frac{1/0.876-\delta}{Y},\qquad
 u_0\le u\le u_0+\frac S2\left(\frac{1/0.876-\delta}{Y}-1\right).
\]
The two endpoints suffice to check $0<x<d/2$. Since $dY<1$,
$(x/y)'_u=(1-dY)/y^2>0$, so the remaining inequalities in
\eqref{eq:parallel-geom} need only be checked at $u_0$. Subtracting
the right side from the left in \eqref{eq:parallel-inverted}
and differentiating with respect to $u$ gives
\[
 \frac{d(dY-1)\sin\tau}{(x\sin\tau+y\cos\tau)^2}
      +S(Y\cos\tau-X\sin\tau)-2 .
\]
This increases with $u$, so it suffices to check the inequality
and positivity of this derivative at $u_0$. The script subdivides
$[2.55,3.75]$ into 2400 closed equal intervals for $S$ and checks
these bounds on each full interval, using
\[
\begin{aligned}
 \sin\tau&=\frac{Y(1-d^2/4)-Xd}{1+d^2/4},&
 \cos\tau&=\frac{X(1-d^2/4)+Yd}{1+d^2/4},\\
 \delta&=2\arctan\frac{X\sin a-XY/2}{1+X^2/2+Y\sin a}.
\end{aligned}
\]
The arctangent argument is between $0$ and $0.3$; its alternating
series is enclosed after 20 terms by including a bound for the next
term. For $0.438\le r\le0.458$ the same script checks $E_r''(S)>0$
on 600 closed equal intervals. The derivatives use
$\delta'=4/(S^2+4)-X'/(2\sin a)$.

\subsection{From the transform to a whole cap}

\begin{proof}[Proof of Theorem~\ref{thm:parallel-caps}]
A common elementary bound for both cases is $R>0.438$ and
$A>0.219$. Indeed, take the four-segment path through
\[
 (0,0),\ (x,y),\ (d/2,1),\ (d-x,y),\ (d,0),
 \qquad (x,y,d)=(0.162,0.455,1.062).
\]
Write $p=\sqrt{x^2+y^2}$ and $q=\sqrt{(d/2-x)^2+(1-y)^2}$.
Its minimum width is one. Width need only be tested normal to hull
edges, since it is concave in angle on intervals with fixed support
vertices. Besides the horizontal base, the two types of edges have
width at least $dy/p>1$ and $(d-x-dy/2)/q>1$ respectively, by
taking the opposite endpoint. Since $2(p+q)<1/0.438$, normalizing
gives the width claim. A unit segment in $K$, together with points
on its two parallel support lines, gives the area claim by summing
two triangle areas. For the unrestricted case we use the stronger
bound $A\ge0.239$ of Keller~\cite{Keller}.

First consider $m=\infty$. Put $t_*=0.04729$,
$D=E_{R_*}(2.55)$ and $A_0=0.239$. Since $E_r(S)$ decreases with
$r$, Theorem~\ref{thm:parallel-transform} yields $F(S)\ge E_{R_*}(S)$
on the stated interval. The script verifies
\[
 E_{R_*}(c_*)>0,\qquad E_{R_*}'(c_*)<-t_*.
\]
By convexity, $F(S)\ge(c_*-S)t_*$ for $2.55\le S\le c_*$.
For $0\le S\le2.55$, monotonicity of $F$ and the average of
$W(v)-Sv$ give
\[
 F(S)\ge \max\{D,\ A_0/R_*-S R_*/2\}.
\]
The two lines meet at $s_A=2(A_0/R_*-D)/R_*$. The script verifies
$0<s_A<2.55$ and $D>(c_*-s_A)t_*$. As $R_*/2>t_*$, this proves
$F(S)\ge(c_*-S)t_*$ also on this interval. For $S<0$ and
$0\le t\le t_*$ one has
$F(S)+St\ge A/R+S(t-R/2)\ge A/R>c_*t$.
For $S\ge c_*$ use $F(S)\ge0$. The supporting-line representation
\[
 W(t)=\inf_{S\in\mathbb R}\{F(S)+St\}
\]
and reflection of the vertical axis of measurement give
\eqref{eq:parallel-caps}. The cap area follows by integration.

For finite $m$, use $t_*=0.0392$ and $A_0=0.219$. The same script
checks the two inequalities at $s_A$ with these constants.
For $2.55\le S\le c_*$ we have
\[
 D_m-\delta=\int_0^\delta \tan^2(z/(2m))\,dz
 \le\frac{\delta\tan^2(\delta/2)}{3m^2},
\]
by convexity of the tangent function. Here $\delta$ increases with
$S$ and, at $c_*$, $\delta<0.2285$ and
$\tan(\delta/2)<0.1148$ by the same half-angle formula above.
Consequently
\[
 0\le E_{R_*}(S)-E_{R_*,m}(S)
 <\frac{R_*(c_*^2+4)\,0.2285\,(0.1148)^2}{12m^2}
 <\frac{0.04t_*}{m^2}.
\]
The constant lower bound $D$ on the interval $[0,2.55]$ incurs
at most this same loss, while the average lower bound is unchanged.
Thus $F(S)\ge(c_*-0.04/m^2-S)t_*$ for $0\le S\le c_*$.
Using $F(S)\ge0$ and the same argument for negative $S$ proves
the finite assertion.
\end{proof}

\subsection{A monotone update of geometric bounds}

Suppose we have a lower bound $L$ on area and a lower profile
$W_0\le W$, for instance the sections of the convex hull of already
placed arcs, extended by zero where empty. Define
$F_0(S)=\sup_t\{W_0(t)-St\}$ and
\[
 J_R(S)=
 \begin{cases}
 E_{r,m}(S),&2.55\le S\le3.75,\\
 E_{r,m}(-S)-SR,&-3.75\le S\le-2.55,\\
 -\infty,&\text{otherwise}.
 \end{cases}
\]
Then
\[
\begin{aligned}
 G_L(S)&=\max\{F_0(S),0,-SR,L/R-SR/2,J_R(S)\},\\
 W_1(t)&=\inf_{S\in\mathbb R}\{G_L(S)+St\}
\end{aligned}
\]
satisfy $W_0\le W_1\le W$ and $A\ge\int_0^R W_1(t)\,dt$, since
$G_L\le F$. One can update $L$ with the largest area bound over
the different directions, then repeat. To certify a lower bound
one must control the full real line in the infimum. For instance,
one can minorize $F_0$ by finitely many known chords and $E_r$
by finitely many tangents where convexity was verified, omitting
that obstacle elsewhere. The resulting piecewise affine bound
can be minimized by endpoints and one-sided limits.

If an outer set has section $[\ell(t),u(t)]$, the new chord bound
forces the entire interval
\[
 [u(t)-W_1(t),\,\ell(t)+W_1(t)]
\]
into $K$ whenever nonempty. A bound exceeding $u(t)-\ell(t)$ rules
out the placement. Applying this to several directions and taking
the convex hull produces an updated inner set $P$. For a proposed
upper area budget $U$ one can then intersect the outer set with
$\{z:|\operatorname{conv}(P\cup\{z\})|\le U\}$. This procedure
requires the support line locations in the chosen frame to be
fixed, or else their uncertainty must be retained when deriving
the forced intervals.

\section{A three-segment container and the cost of extending it}
\label{sec:a14}

In this section $K_0$ is the intersection of the eleven half-planes
$n_i\cdot x\le h_i$ in Table~\ref{tab:a14core}. Put $n_i=(a_i,b_i)$.
The four- and six-segment results below use only the integer data.
The assertion that $K_0$ covers \emph{every} three-segment path involves
a larger computation. We give its precise test and the reported counts
separately, to make the dependencies clear.

\begin{table}[htbp]
\centering
\caption{Integer data for $K_0$. Row $i$ meets row $i+1$ at $P_i$,
with indices modulo eleven.}\label{tab:a14core}
\small
\begin{tabular}{rrrr}
\toprule
$i$&$a_i$&$b_i$&$h_i$\\
\midrule
0&82544124013604&56448805043391&102293768239416\\
1&-33166035405013&94339886026608&9940597724521\\
2&-37503722680403&92700975103347&5772362387371\\
3&-41674430141782&90902375504481&2091171809717\\
4&-42209595551920&-90655115924824&-22896564765005\\
5&-39344370549816&-91934871001371&-22245792468245\\
6&-36464533267834&-93114648759253&-21472620876765\\
7&-33572517887225&-94195998018557&-20581765808177\\
8&-30670890634843&-95180336559951&-19577663024319\\
9&-23035071992402&-97310767432514&-14903503468367\\
10&0&-100000000000000&0\\
\bottomrule
\end{tabular}
\end{table}

Here are short reproducible instructions for checking the coordinates.
For consecutive rows $i,j$, put $d=\det(n_i,n_j)$ and form
\[
 P_i=(h_i b_j-b_i h_j,\ a_i h_j-h_i a_j)/d.
\]
All eleven $d$ are positive. Substitution gives strict inequalities in
each of the other nine rows. The resulting shoelace sum gives
\[
 \left\lfloor 10^{34}|K_0|\right\rfloor
 =2430999799999993527422225721638280.
\]
In particular $|K_0|<0.24309998$.

\subsection{A finite rotation calculation}
\label{sec:a14rotation}

Write $J$ for the larger polygon whose successive counterclockwise
vertices are the following vectors $v_i$ divided by $M=10^5$,
starting with $v_0$.
\[
\begin{array}{rrr}
(24841,13690)&(28140,12154)&(31276,10812)\\
(34390,9592)&(37484,8490)&(61429,773)\\
(64699,-1)&(123928,-1)&(94098,43619)\\
(81980,39521)&(72870,35711)&
\end{array}
\]
Let $N_i=(v_{i+1,y}-v_{i,y},v_{i,x}-v_{i+1,x})$ and
$H_i=N_i\cdot v_i$. Direct substitution gives
$N_i\cdot v_j<H_i$ for $j\ne i,i+1$ and
$M N_i\cdot P_j\le H_i$ for every $i,j$. Thus $K_0\subseteq J$,
and $|J|=\sum_i H_i/(2M^2)=0.2432843298$.

\begin{proposition}\label{prop:a14rotation}
Let $W$ have successive steps
$(5,12),(6,8),(6,-8),(5,-12)$ divided by $46$.
The least dilation of $K_0$ admitting a congruent copy of $W$ is
\[
 \frac{48659057467233797268554328687}
      {48451991710553080296928225058}>1 .
\]
Let $V$ have successive steps
\[
 (1235,4978),\ (2433,5408),\ (4146,4486),\
 (4146,-4486),\ (2433,-5408),\ (1235,-4978)
\]
divided by $34337$. Among convex sets containing $sJ$ and a congruent
copy of $V$, the minimum area for $0.999966\le s\le1.0005$ is
\begin{equation}\label{eq:a14repair}
 \frac{131714253}{625000000}s^2+
 \frac{82265706731}{2496299900000}s.
\end{equation}
\end{proposition}

\begin{proof}
Both paths are symmetric about their perpendicular bisectors, so
rotations and translations suffice. The length of $W$ is one and that
of $V$ is less than one, by summing the Euclidean step lengths.

Here and below a \emph{record} is constructed from rows
$(u_i,g_i)$ and integer vertices $p$ of the path before division by
its denominator $Q$. Use all triples $i<j<k$ and put
\[
 w_i=\det(u_j,u_k),\qquad w_j=\det(u_k,u_i),\qquad
 w_k=\det(u_i,u_j).
\]
Keep triples with all three weights positive. For each triple independently
assign any path vertex $p_l$ to each of its three rows $l$, allowing
repetitions, and record
\[
 A=\sum_l w_l u_l\cdot p_l,\qquad
 B=\sum_l w_l\det(p_l,u_l),\qquad
 Y=\sum_l w_l g_l,\qquad D=\max_l w_l .
\]
The identity $\sum_l w_l u_l=0$ removes any translation.

For $W$ use $(u_i,g_i)=(n_i,h_i)$ and $Q=46$. At an angle $\theta$,
translation into a dilation by $\mu$ is possible exactly when
\[
 A\cos\theta+B\sin\theta\le \mu QY
\]
for every record. Indeed the translation must belong to half-planes
whose offsets are obtained by subtracting the maximum vertex projections.
An empty intersection is witnessed by at most three of them by Helly's
theorem. No two normals are parallel, and an infeasible triple must
positively span the plane. For such a triple feasibility is precisely
the weighted inequality above, evaluated at the three maxima, since
the image of the translation map is the plane perpendicular to the
weight vector. Each $Y>0$ by the existence of an interior point.
The smallest dilation is therefore the minimum support value of the
convex hull of $(A,B)/(QY)$ over all unit directions.

For $V$ use $(u_i,g_i)=(N_i,H_i)$ and $Q=34337$.
Let $K$ contain $sJ$ and the rotated, translated path. Put
$e_i=M h_K(N_i)-sH_i\ge0$, where $h_K$ denotes the support function.
The elementary mixed-area inequality gives
\[
 2|K|\ge 2s^2|J|+\frac{s}{M^2}\sum_i e_i .
\]
Indeed, for polygons $P\subseteq K$ and outward normals scaled by
the corresponding edge lengths, $\sum_P h_K=\sum_K h_P\le 2|K|$.
The identity follows by merging the cyclic edge lists, inserting zero
edges whenever necessary, and telescoping the determinants of the
paired vertices. Approximation by polygons containing $P$ gives the
compact convex case. Apply this with $P=sJ$. Since $w_l/D\le1$,
\[
 \sum_i e_i\ge
 \frac{M(A\cos\theta+B\sin\theta)-sQY}{QD}.
\]

On the triple $(6,7,8)$ maximize $A$ by taking the largest projection
in each row. Denoting this record by a subscript 0 gives
\[
 \begin{aligned}
 A_0&=584701865276447880,& Y_0&=1681465491037890000,\\
 D_0&=2583568980,& D_0&=w_8.
 \end{aligned}
\]
We claim $\sum_i e_i\ge L(s)=(MA_0-sQY_0)/(QD_0)$ at every angle.
For each record form
\[
 d=\max_{s\in\{0.999966,1.0005\}}
       \{MA_0D+sQ(YD_0-Y_0D)\}.
\]
All $d$ are positive. The hull of $MD_0(A,B)/d$ contains the unit
disk by the check below. A support value at least one then gives the desired
record after multiplication by $d$, since the offset is affine in $s$.

For reproducibility, here is the entire disk check for both calculations.
Represent each rational point by $(X,Y,Z)$ with $Z>0$ and Cartesian
coordinates $(X/Z,Y/Z)$. Clear the factor $10^6$ in the two endpoint
offsets before forming the homogeneous triples. Use both of the
following lists.
\[
\begin{array}{lrrr}
\toprule
\text{points} & \text{records} & \text{hull edges} & \text{tangencies}\\
\midrule
(A,B,QY)\text{ for } W &2625&21&1\\
(MD_0A,MD_0B,d)\text{ for } V &7203&24&1\\
\bottomrule
\end{array}
\]
Sort by Cartesian $x$ then $y$ using cross multiplication, removing
duplicates. For the sorted list and its reverse start an empty stack.
Before pushing the next point, pop the last point while the last two
points and the next point have nonpositive three-by-three determinant.
Omit the last point of each finished stack and concatenate the two.
For each successive pair $a,b$ of this cyclic list, check that
$\det(a,b,p)\ge0$ for all input points $p$. Write
$(l_1,l_2,l_3)=a\times b$. Test
\[
 l_3>0,\qquad d_r^2l_3^2\ge n_r^2(l_1^2+l_2^2),
\]
where $n_r/d_r$ is the fraction in the proposition for $W$ and one
for $V$. The last column counts equalities in the squared test.
These finite comparisons verify both disk inclusions and give exact
attainment of the minimum support for $W$.

To attain the area bound, write $p_0,\ldots,p_6$ for the successive
integer vertices of $V$, with $p_0=0$. Keep its initial orientation.
Choose the translation $z$ from
\[
 MN_6\cdot z=sH_6,\qquad MN_7\cdot(z+p_4/Q)=sH_7.
\]
At both endpoints of the interval, substitution gives
$MN_i\cdot(z+p_j/Q)-sH_i\le0$ for every pair except $(i,j)=(8,3)$,
where the value is $L(s)>0$. Affinity extends these comparisons
throughout the interval. Adding the summit to $sJ$ thus adds just
one triangle of area $sL(s)/(2M^2)$. Substituting the displayed
integers gives \eqref{eq:a14repair}.
\end{proof}

At $s=1$, formula \eqref{eq:a14repair} gives
$3802143432993497/15601874375000000>0.243697588774$.
The lower bound persists if the path is extended to length one.
It applies to arbitrary convex enlargements, including those with curved
boundaries.

\subsection{All three-segment paths}
\label{sec:a14bern}

The reported computation gives $\alpha_3\le|K_0|<0.24309998$.
We give the acceptance criterion, a reconstruction procedure and the
counts of the original calculation. The full subdivision and its
corner data are not part of this manuscript. Thus the assertion about
the whole parameter domain requires reproduction of the computation.
The geometric statements using only Table~\ref{tab:a14core} are
independent of that assertion.

Pad with zero steps as necessary. Convexity allows us to normalize the
total length to one by contracting a placed path about a point of the
container. A constant path is immediate. Reverse the order if needed
to make the first step no longer than the third. With the middle
direction horizontal to the right and the first step in the closed
lower half-plane, the steps in complex notation are
\[
 r(1-p)\frac{\sigma(1-t^2)-2it}{1+t^2},\qquad
 1-2r,\qquad
 r(1+p)\frac{\eta(1-q^2)+2\tau i q}{1+q^2},
\]
where $0\le r\le1/2$ and $0\le t,p,q\le1$. The three signs
$\sigma,\eta,\tau$ are independent. A vanishing middle step allows
a free choice of its direction. The sum of the two outer lengths is
$2r$ and their difference is $2rp$. The rational circle charts cover
all allowed directions. Let $X_j$, $0\le j\le3$, be the partial sums
starting with zero. Put
\[
 o=(74,18)/100,\qquad H_i=h_i-n_i\cdot o>0,\qquad
 D=(1+t^2)(1+q^2).
\]

\begin{lemma}\label{lem:a14box}
Take a closed parameter box. Each proposed placement $l$ has a fixed
choice of identity or conjugation $X_j\mapsto X_j^{(l)}$, a constant
vector $w_0$ of norm at most one, and complex multiaffine interpolants
$w,b$ specified at the sixteen corners. Require $w\cdot w_0>0$ at
each corner. The inner product is real Euclidean, whereas juxtaposition
of complex variables denotes multiplication. Form
\[
 S^{(l)}_{ij}=D\left(w\cdot w_0-
 \frac{n_i\cdot(wX_j^{(l)}+b)}{H_i}\right).
\]
Use tensor Bernstein coefficients on the box of multidegree
$(2,3,2,3)$ in the order $(r,t,p,q)$. At each index $k$ let
$L_{lk}$ be the minimum of these coefficients over all 44 pairs $(i,j)$.
If nonnegative weights $\lambda_l$ summing to one satisfy
$\sum_l\lambda_l L_{lk}\ge0$ at every index, all paths in the box fit.
\end{lemma}

\begin{proof}
For basis functions $B_k\ge0$, the polynomial
$F_l=\sum_k L_{lk}B_k$ bounds each $S^{(l)}_{ij}$ from below.
At every point of the box, $\sum_l\lambda_l F_l\ge0$. Choose one
$l$ with $F_l\ge0$. By interpolation $0<w\cdot w_0\le |w|$.
The single isometry
\[
 X_j\longmapsto o+(w X_j^{(l)}+b)/|w|
\]
therefore puts all four vertices in all eleven half-planes. Convexity
handles each intervening segment.
\end{proof}

\paragraph{Arithmetic.}
The polynomials $D$ and $DX_j^{(l)}$ have multidegree at most
$\mathbf e=(1,2,1,2)$. For an angle parameter on $[a,b]$ the
Bernstein triples for $1\pm t^2$ and $2t$ are respectively
$1\pm uv$ and $u+v$ for $(u,v)=(a,a),(a,b),(b,b)$. The two
length parameters use endpoints. This gives 36 entries before
multiplication by the corner interpolants. For such an array $F$
and a corner array $G$, the product coefficient at $k$ is
\[
 \sum_{\substack{j+l=k\\0\le j\le\mathbf e,\ 0\le l\le\mathbf1}}
 F_jG_l \prod_{a=1}^4
 \frac{\binom{e_a}{j_a}}{\binom{e_a+1}{k_a}} .
\]
The index inequalities are componentwise. There are 144 output
entries. All operations, including minima and the final weight test,
can use rational numbers.

The reported search used a common dyadic denominator $N\le2^{46}$
for the box, $M'=10^{11}$ for the corners, and $M'+2$ for $w_0$.
Multiply the output entries by the common positive factor
$N^6 M'(M'+2)\prod_a\binom{e_a+1}{k_a}$.
If $G$ is the scaled numerator for $D(w\cdot w_0)$ and $(X,Y)$
the corresponding integer pair for $D(wX_j^{(l)}+b)$ with the factor
$M'+2$ omitted, the quantity to minimize over the 44 constraints is
\[
 \frac{h'_iG-100(M'+2)(a_iX+b_iY)}{h'_i},\qquad
 h'_i=100h_i-74a_i-18b_i.
\]
Common factors can be dropped only at a fixed index across all
placements. For at most three placements the weight test amounts to
intersecting a point, segment or triangle with 144 closed half-spaces.

\paragraph{Reconstruction.}
Use charts numbered $0$ through $7$, with the low, middle and high
bits indicating negative $\sigma,\eta,\tau$ respectively. In chart
0 split the $r$ interval at $1/4,11/32,3/8$, and in chart 4 at
$1/4,3/8$. The six other charts each start with one box.
For each root apply the following recursion. Candidate generation
is heuristic and may be replaced without changing the test.

\begin{enumerate}
\item At the centre and corners try both conjugations. Use the rotation
calculation of Section~\ref{sec:a14rotation} with the four rational
vertices. Keep outward normals of edges of the rotation hull on which
the perpendicular foot from the origin lies. The dilation $s$ is the
support value in the unit normal direction. For a record giving an
endpoint of the edge, use its first two active rows to solve for a
translation $z$ into $sK_0$. Use the resulting rotation and $z-so$ as
corner data, rounding their components to multiples of $1/M'$.
For $w_0$ round the centre rotation to the same grid, then multiply
by $M'/(M'+2)$. Check the norm and dot products after rounding.
\item Try the best constant placement at the centre. If it fails,
try centre directions in increasing order of dilation. With
$s_{\min}$ the best centre dilation, retain candidates up to
$1+1.2(1-s_{\min})$ on charts 0 and 4, and up to one elsewhere.
Skip directions whose dot product with an already tried direction of
the same handedness exceeds $0.995$. At each corner use that
handedness and require the dot product $c$ with the centre direction
to be at least $0.32$. Minimize the score $s+1-c$ among these choices.
A failed selection discards that candidate.
\item Test individual candidates by Lemma~\ref{lem:a14box}. Also try
pairs in charts 0 and 4, and triples in chart 0 for
$11/32\le r\le1/2$. The reported search rounded the midpoint of a
feasible weight interval to the $10^{-6}$ grid. For triples, it rounded
two coordinates of the mean of the clipped polygon's vertices to the
$10^{-9}$ grid, choosing the third to make the sum one. Check every
weight and all 144 inequalities exactly before accepting the box.
\item If the test fails, bisect along a coordinate maximizing, in order,
\[
 \kappa\Delta r,\quad
 \frac{\sqrt{h(1-p_c)}}{1+t_c^2}\Delta t,\quad
 0.55h\Delta p,\quad
 \frac{\sqrt{h(1+p_c)}}{1+q_c^2}\Delta q ,
\]
where $h$ is the upper endpoint of $r$, subscripts $c$ denote centres,
and $\Delta$ denotes interval length. Use $\kappa=1/2$ in root boxes
of charts 0 and 4 with upper endpoint at most $3/8$, and $\kappa=1$
elsewhere. Check both closed children. An unfinished branch gives
no conclusion.
\end{enumerate}

As an alternative, for fixed rational references and handednesses,
absorb each positive weight into both its interpolants. Replace
$L_{lk}$ by variables bounded above by every corresponding scaled
coefficient, requiring their sum over $l$ to be nonnegative at each
$k$. Require each scaled corner dot product to be at least one.
This is rational linear feasibility. One may multiply all weighted
data by a common positive constant to meet the last requirement.
Conversely a solution works with equal weights. Omit unused placements.

\begin{center}
\small
\begin{tabular}{crrrr}
\toprule
Chart&Leaves&Two placements&Three placements&Max.\ depth\\
\midrule
0&16870&5382&1300&42\\
1&3422&0&0&25\\
2&24478&0&0&34\\
3&3251&0&0&25\\
4&23754&3209&0&30\\
5&16562&0&0&33\\
6&12483&0&0&28\\
7&17483&0&0&24\\
\midrule
Total&118303&8591&1300&42\\
\bottomrule
\end{tabular}
\end{center}
These are the reported counts for the original search. The multiple
placement columns are disjoint. A different successful search may
produce a different subdivision. A successful check of all thirteen
roots implies $\alpha_3\le |K_0|<0.24309998$.
Proposition~\ref{prop:a14rotation} would then distinguish coverage
of three and four segments in this particular container. The strict
inequality $\alpha_3<\alpha_4$ does not follow.

\subsection{The universal-cover calculation and its dependencies}
\label{sec:a14report}

We record a separate computation for general rectifiable paths.
The proposed area bound is $\alpha<0.243681319311418$.
Its large certificate trees are absent from this manuscript.
We treat this value as a computational report. No lower bound proved
above requires the universality of this polygon.

Let $P$ be the nonagon in Table 2 of Choi's preprint.\footnote{Junhui
Choi, \emph{A convex nonagon of area less than 0.243698 that covers
every arc of unit length}, version 1, 23 December 2026,
\href{https://hexagonmath.org/pdf/2612.06126v1}{hexagon:2612.06126v1},
Theorem 1.1 and Table 2. Choi's certificate has
\href{https://doi.org/10.5281/zenodo.25536235}{DOI 10.5281/zenodo.25536235}.}
Here use rows $(d_i,g_i)$ obtained by dividing all three columns of
Choi's integer data by $10^{10}$, with his indexing $0,\ldots,8$.
Append rows
\[
 (d_{j+5},g_{j+5})=0.505(d_j,g_j)+0.495(d_{j+1},g_{j+1})
 -(0,0,0.000491),\qquad j=4,5,
\]
to obtain $P_*$. Set
$(d_{11},g_{11})=0.97(d_4,g_4)+0.03(d_9,g_9)$ and
\[
 K(q)=P_*\cap\{x:d_{11}\cdot x\le g_{11}-q\},\qquad
 q_0=0.00003395.
\]
The area check is short. Intersect successive lines in cyclic order
$0,1,2,3,4,11,9,5,10,6,7,8$. The shoelace formula gives
\[
 |K(q_0)|=|P_*|-\frac{q_0^2}{2(0.97)(0.03)\det(d_4,d_9)}
   =0.243681319311417619\ldots .
\]
The covering argument has three distinct inputs. It invokes Choi's
Theorem 1.1 for $P$, two earlier cutting certificates for $P_*$,
and a final calculation for the passage from $P_*$ to $K(q_0)$.

\paragraph{Structure of the last calculation.}
If a path fits in $P_*$ but fails in $K(q_0)$, a finite sample already
fails there, by taking nested increasingly dense samples and using
compactness of the admissible isometries. The convex hull of the sample
has a vertex path of length at most one. At the last feasible
$q<q_0$ the placed hull touches row 11. The rotation formula above
expresses the minimum dilation at each angle as a maximum of finitely
many linear functions of sine and cosine. At a local minimum some
active triple has nonpositive angular derivative, by the left derivative
of that maximum. The reported contact tests leave triples $(0,i,j)$,
$1\le i\le3$, $5\le j\le10$. Together with the new contact, each
triple yields eight orders up to reversal. Indeed a shortest vertex
path has no crossings, so each prefix must be a cyclic interval of
the hull vertices. Two alternating pairs, one in a prefix and the
other in its complement, would force a crossing. Tied support labels
are inserted consecutively at a common vertex, preserving this rule.

Alternative placements in inscribed test polygons supply further
constraints under the hypothesis of failure. At a fixed orientation
one branches over the maximizing triple and its support vertices.
For a nonnegative combination of the resulting rows, translate the
first labelled point to zero and balance its coefficient. An inequality
$\sum_l f_l\cdot p_l\ge b$ with $\sum_l f_l=0$ implies
\[
 b\le\max_I\left\|\sum_{l\in I}f_l\right\|
\]
by expanding in consecutive displacements along the path. Here $I$
runs over possible prefixes, and one uses the unit length bound.
Extra scalar variables in $[0,1]$ can be eliminated by subtracting
the positive parts of their coefficients from $b$. A strict reverse
inequality excludes the branch. The fixed-angle search reports 143
initial cases, 134824 leaves and 26062316 squared-norm comparisons.

The exceptional case uses rows $0,3,8$ and the order of labels
$8,0,11,3$. It tests rotations $\pi+2\arctan t$ for
$-0.02\le t\le0.05$. One seeks a simultaneous contact with $0,3,8$
via a crossing of their balanced support sum, verifying the other
rows at every possible crossing and tightening row 4 by $0.000035$.
For prefix sums $u+R(t)^{\mathsf T}v$ and threshold $b>0$, multiplying
$b^2-\|u+R(t)^{\mathsf T}v\|^2$ by $1+t^2$ yields the quadratic
\[
 (b^2-\|u\|^2-\|v\|^2)(1+t^2)
 +2(u\cdot v)(1-t^2)+4t\det(u,v).
\]
Its three Bernstein coefficients on each subinterval suffice to
certify strict positivity. The report lists 1030 intervals or points
and 7194 prefix tests. These counts describe the additional checks
needed to establish the proposed bound. They cannot replace the
individual multipliers and branch data.

\section{A fixed core and a family of pointed arcs}\label{sec:crown-family}

How much area does it cost to retain the polygon $K_0$ when additional
worms must fit? We solve this extension problem exactly for a family of
unit arcs. For their polygonal counterparts we prove that each increase
of two in the number of segments strictly increases the minimum area.
The lower bounds allow part of $K_0$ to be discarded. Throughout these
sections, a cover contains an isometric copy of each requested worm,
with the isometry chosen separately for each worm and reflections allowed.

\subsection{The core}
Write the inequalities in Table~\ref{tab:a14core} as
$a_i x+b_i y\le h_i$, starting with row zero. Let $P_i$ be the intersection
of the boundary lines of rows $i$ and $i+1$, with indices modulo $11$.
Delete $P_1$ and take the convex hull
\[
 J_-=\operatorname{conv}(P_0,P_2,P_3,\ldots,P_{10}),
 \qquad |J_-|=0.24281374562666824\ldots .
\]
We require the closed convex cover $K$ to contain $\lambda J_-$ in fixed
coordinates, where $0.9998\le\lambda\le1$. Put $Z_i=\lambda P_i$ and set
\[
 \begin{aligned}
 \beta&=b_0/a_0, & Z_{10}&=(O,0), & r_0&=y_{Z_0}, & p&=y_{Z_2},\\
 C&=O-x_{Z_2}-\beta p, & w&=O-x_{Z_9}, & A_0&=|\lambda J_-|.
 \end{aligned}
\]
Thus $Z_0=(O-\beta r_0,r_0)$. At $\lambda=1$ the values of
$\beta,r_0,p,C$ are approximately $0.68386219$, $0.43617850$,
$0.35705641$, $0.26643355$, respectively. The interval calculations used
below are specified in Section~\ref{sec:crown-check}.

\subsection{Construction}
Choose $B,S$ independently in the ranges
\[
 0.672\le B\le0.685,\qquad 3\le S\le3.45,\qquad \Gamma=S-B .
\]
Define angles $a,b\in(0,\pi/2)$ and direction parameters by
\[
 \begin{aligned}
 \cot b&=B-\frac{1+B^2}{2S}, & c&=\cos b, & s&=\sin b,\\
 \cos a&=c/2, & \delta&=a-b, & \rho&=c+s/S,\\
 \nu&=\Gamma s/S, & k&=(\rho+\Gamma\nu)/S .
 \end{aligned}
\]
Expansion gives $\rho^2+\nu^2=1$ and $c\rho+sk=1$. For
$m\in\{1,2,\ldots\}\cup\{\infty\}$ set
\[
 D_\infty(\delta)=\delta,\qquad
 D_m(\delta)=2m\tan\frac{\delta}{2m}\quad(m<\infty),\qquad
 T_m(B,S)=\frac{1}{2(s+D_m)},\qquad \kappa_m=D_m/s .
\]
Suppressing the argument of $D_m$, write $T=T_m(B,S)$ and let the
third parameter range over $0.436\le R\le T$. Define
\[
 H=T+\kappa_m(T-R),\qquad d=R/\sin a,\qquad \ell=d\cos a .
\]
The lengths $u,t$ solve
\begin{equation}\label{eq:crown-lengths}
 cu+\rho t=Rs-d/2,\qquad su+kt=H-Rc .
\end{equation}
The coefficient $\rho-ck/s$ after elimination of $u$ is positive.

Write $e(\theta)=(\cos\theta,\sin\theta)$ and
$n(\theta)=(-\sin\theta,\cos\theta)$. The endpoints are $A=(0,0)$ and
$D=(d,0)$. First construct a path with two circular pieces.
From $A$ follow $e(a)$ for length $\ell$ to $D+Rn(a)$, then follow
$D+Rn(\theta)$ as $\theta$ decreases from $a$ to $b$. Travel a distance
$u$ in direction $e(b)$ to the left shoulder
\[
 L=(x,Y)=(d-Rs+cu,Rc+su).
\]
A final segment of length $t$ in direction $(\rho,\nu)$ reaches
$M=(d/2,y)$, where $y=Y+\nu t$. Reflect this half about the line
of abscissa $d/2$ and traverse the reflection in reverse to arrive at
$D$. Write $N=(d-x,Y)$ for the right shoulder.

For $m=\infty$ this completes the construction. For finite $m$ replace
the part from $A$ to $L$ by $m+1$ successive tangents in directions
$e(a-j\delta/m)$, $0\le j\le m$. With $q_m=R\tan(\delta/(2m))$, their
first and last lengths are $\ell+q_m$ and $u+q_m$, and the intervening
lengths are $2q_m$. Indeed the two tangents at the ends of each subarc
meet at distance $q_m$ from their points of contact. Reflect as before.
The resulting family $\mathcal W_m$ consists of paths with $2m+4$
segments when $m$ is finite. By \eqref{eq:crown-lengths},
\[
 \ell+u+t-sH=\ell-sRc+c^2u+c\rho t=0 .
\]
The full length is therefore $2sH+2D_mR=1$. Each subarc lies in the
triangle formed by its chord and its endpoint tangents. Consequently
the polygonal path has a convex hull containing the two-arc path for
the \emph{same} $H,R$, without rescaling.

We shall use the following uniform bounds.
\begin{equation}\label{eq:crown-rough}
 \begin{gathered}
 0.441<T<0.445,\qquad 0.21<\kappa_m<0.26,\qquad 1\le H/R<1.03,\\
 1<d/R<1.04,\qquad u/R>0.25,\qquad 0<t/R<0.5,\qquad y/R>0.95,\\
 0.38<\tan(b/2)<0.68,\qquad 0.38<c<0.44,\qquad s>0.88 .
 \end{gathered}
\end{equation}
Since $0<\arg(\rho,\nu)<b<a$, the tangent angles decrease from $a$
to $-a$ and the path is the graph of a concave function.

\section{A support inequality in every orientation}\label{sec:crown-support}

For a compact convex body $K$ write $h_K(v)=\max_{P\in K}v\cdot P$.
For the slopes $B,\Gamma$ put
\[
 F(K)=h_K(1,B)+h_K(-1,\Gamma)+S h_K(0,-1),\quad
 H_K=F(K)/S,\quad R_K=h_K(0,1)+h_K(0,-1).
\]
Both heights are translation invariant. Evaluating the first two
supports at a highest point shows $H_K\ge R_K$. For a path these
quantities refer to its convex hull.

\begin{lemma}\label{lem:crown-turn}
Every isometric image $W$ of the worm with parameters $B,S,R,m$
satisfies $F(W)\ge SH$ or $R_W\ge R$.
\end{lemma}
\begin{proof}
By the hull inclusion it suffices to handle the circular construction
with the given $H,R$. Its reflection symmetry reduces all placements to
rotations through $\pm v,\pi\pm v$, $0\le v\le\pi/2$, followed by
translations. All four vertical widths agree. Set
$v_0=2\arctan(0.06)$ and $v_1=2\arctan(0.38)$.

For $v\ge a$ the endpoints give vertical separation $d\sin v\ge R$.
For $b\le v\le a$ the points $D+Rn(v)$ and $D$ have separation $R$
after rotation through $-v$. For $v_1\le v\le b$ rotate through $v$.
The height of $N$ above $A$ is $R\cos(b-v)+u\sin(b-v)\ge R$, since
\[
 \tan((b-v)/2)\le\frac{0.68-0.38}{1+0.68\cdot0.38}<0.25<u/R .
\]
For $v_0\le v\le v_1$, the height of $M$ above $A$, divided by $R$,
exceeds $\tfrac12\sin v+0.95\cos v$. This concave function exceeds
one at both endpoints.

It remains to treat $v\le v_0$. Equation~\eqref{eq:crown-lengths}
gives $\rho t+BY+\Gamma y=SH$. For a rotation through $v$ evaluate the
three supports in $F$ at the images of $N,M,A$, respectively. For
$-v$ use $N,M,D$. Each bound is $SH\cos v+J\sin v$, with respective
coefficients
\[
 B(d-x)+\Gamma d/2+y-Y,\qquad Bx+\Gamma d/2-y+Y .
\]
Both exceed $0.06SH$ by $\Gamma\ge2.315$ and $0\le y-Y\le t<R/2$.
As $\tan(v/2)\le0.06$, this gives $F\ge SH$. For $\pi\pm v$ use $A,D,M$,
which give
\[
 F\ge(d+Sy)\cos v-|\Gamma-B|(d/2)\sin v>SH .
\]
Indeed $(F-SH)/R$ exceeds
$0.992-3.45(1.03-0.992\cdot0.95)-3.45\cdot0.52\cdot0.12>0$
by \eqref{eq:crown-rough}.
\end{proof}

If $K$ covers $\mathcal W_m$ and $R_K\ge0.436$, then for each $B,S$,
\[
 H_K\ge T_m(B,S)+\kappa_m\bigl(T_m(B,S)-R_K\bigr).
\]
When $R_K<T_m(B,S)$, take $R$ decreasing to $R_K$ from above in
Lemma~\ref{lem:crown-turn}. Otherwise $H_K\ge R_K$ suffices.
The function $T_m$ decreases in $B$ by Section~\ref{sec:crown-check}.
With $\eta=0.21$, for every $B\le\beta$ in the allowed range this proves
\begin{equation}\label{eq:crown-height}
 H_K\ge\max\{R_K,(1+\eta)T_m(\beta,S)-\eta R_K\}.
\end{equation}

\section{Choosing the slopes from a highest point}\label{sec:crown-lower}

\begin{theorem}\label{thm:crown-lower}
Fix $\lambda\in[0.9998,1]$ and $m\in\{1,2,\ldots\}\cup\{\infty\}$.
Write $T(S)=T_m(\beta,S)$. There is a unique solution $S_*\in(3.08,3.11)$
of
\begin{equation}\label{eq:crown-root}
 p+C/S_*=T(S_*)=:T_* .
\end{equation}
Every closed convex cover $K$ of $\mathcal W_m$ containing $\lambda J_-$
satisfies
\begin{equation}\label{eq:crown-area}
 |K|\ge A_m:=A_0+\tfrac12 C(T_*-r_0).
\end{equation}
Equality requires $K=\operatorname{conv}(Q_*,Z_2,\ldots,Z_{10})$,
where $Q_*=(O-\beta T_*,T_*)$.
\end{theorem}

\begin{proof}
The difference $p+C/S-T(S)$ changes sign from positive to negative
between $3.08$ and $3.11$. Its derivative is negative throughout
$[3,3.45]$ by $-0.005<T'<0$ and $C>0.2663$. The sign tests and
$T_*<0.4434$ are detailed in Section~\ref{sec:crown-check}.
The right side of \eqref{eq:crown-area} is less than $0.2438$ by
these bounds and the core data. We may assume $|K|<0.2438$.
In particular $K$ is compact since it contains a fixed disk of
positive radius.

\smallskip\noindent\emph{Area from edge supports.}
If $P\subseteq K$ is a counterclockwise convex polygon, associate to
each edge $UV$ the outward normal $n=(y_V-y_U,x_U-x_V)$ without
normalization. Then
\begin{equation}\label{eq:crown-mixed}
 2|K|\ge2|P|+\sum_{UV}\bigl(h_K(n)-h_P(n)\bigr).
\end{equation}
For polygons the shoelace formula gives $\sum_P h_P(n)=2|P|$ and
mixed area symmetry gives $\sum_P h_K(n)=\sum_K h_P(n)\le2|K|$.
For the symmetry identity, merge the lists of oriented edges by
direction, inserting zero edges where necessary. If $U_i,V_i$ are
the synchronized vertices, the two increments at each step are parallel
or one vanishes. Expanding and summing
$\det(U_{i+1},V_{i+1})-\det(U_i,V_i)$ gives the identity, since each
other vertex at that step realizes the relevant support. For general
$K$, take the convex hull of $P$ and points of $K$ attaining all the
finitely many supports used on the right. The polygonal result for
this hull suffices.

\smallskip\noindent\emph{A polygon inside the cover.}
Take a highest point of $K$ and write
\[
 Q=(O-\beta r-X,r),\qquad d_0=-\min_K y\ge0,\qquad R_K=r+d_0 .
\]
Set $\Delta_0=2(0.2438-A_0)$, $S_0=C/(r_0-p)$.
Apply \eqref{eq:crown-mixed} to the core. All summands are nonnegative.
Testing the normals of $Z_{10}Z_0$ and $Z_0Z_2$ separately at $Q$ gives
\begin{equation}\label{eq:crown-X}
 -\frac{\Delta_0}{r_0}\le X\le
 \frac{\Delta_0}{r_0-p}-S_0(r-r_0),\qquad r_0\le r<0.446 .
\end{equation}
Use the following upper chain, leaving the boundary from $Z_2$ through
$Z_{10}$ unchanged. The same choice specifies $B$ and $z$.
\[
\begin{array}{cccc}
 \text{Case}&\text{Upper chain}&B&z\\ \hline
 X\ge0&Z_{10},Z_0,Q,Z_2&\beta&C-X\\
 X<0&Z_{10},Q,Z_2&\beta+X/r&C-pX/r
\end{array}
\]
In either case take $S=z/(r-p)$ and $\Gamma=S-B$.
The normal of $QZ_2$ is $(r-p)(-1,\Gamma)$. Equation~\eqref{eq:crown-X}
implies $0.672<B\le\beta$ and $3<S<3.45$. Indeed
$C-X\ge S_0(r-p)-\Delta_0/(r_0-p)$ and for $X<0$ one has
$z=C-X+X(r-p)/r$. Thus in both cases
\[
 S_0-\frac{\Delta_0}{(r_0-p)^2}-\frac{\Delta_0}{r_0^2}
 \le S\le S_0+\frac{\Delta_0}{r_0(r_0-p)} .
\]
The chain defines a convex polygon in $K$. At $Z_2$ this follows from
$\Gamma>b_3/(-a_3)$, since $\beta+b_3/(-a_3)<2.87$.
For $X\ge0$ the three points $Z_0,Q,Z_2$ have coordinates
$(0,r_0),(X,r),(C,p)$ in the orientation-reversing coordinates
$(O-x-\beta y,y)$. Their turn determinant is
$-X(r_0-p)-C(r-r_0)\le0$. The preceding turn at $Z_0$ is also convex
since $X\ge0$. For $X<0$ the two sloping sides meet at $Q$ with
$S>0$. Repeated points may be omitted and collinear edges subdivided.

\smallskip\noindent\emph{Allowing the bottom support to move.}
Set $E=h_K(1,B)-O\ge0$ and
$L'=h_K(-1,\Gamma)-(-x_Q+\Gamma r)\ge0$. Then
\[
 S(H_K-r)=E+L'+\max\{X,0\}+S d_0 .
\]
For $X\ge0$ the shoelace formula gives an increment in twice the
area of $C(r-r_0)+(r_0-p)X$ over the core. Keep the contributions
of $Z_{10}Z_0,QZ_2,Z_9Z_{10}$ in \eqref{eq:crown-mixed}. They yield
\[
 \begin{aligned}
 2(|K|-A_0)&\ge C(r-r_0)+(r_0-p)X+r_0E+(r-p)L'+w d_0\\
 &=z(H_K-r_0)+(r_0-r+p)E+(w-z)d_0 .
 \end{aligned}
\]
For $X<0$ the increment in twice the area is $zr-Cr_0$ and we obtain
\[
 \begin{aligned}
 2(|K|-A_0)&\ge zr-Cr_0+rE+(r-p)L'+w d_0\\
 &=zH_K-Cr_0+pE+(w-z)d_0 .
 \end{aligned}
\]
Both coefficients of $E$ are positive. Moreover $w>(1+\eta)z$.
The term $(w-z)d_0$ thus absorbs the loss $\eta z d_0$ on substituting
$R_K=r+d_0$ in \eqref{eq:crown-height}, which applies as
$r_0>0.436$. With $r=p+z/S$ put
\[
 G_S(z)=\max\{p+z/S,(1+\eta)T(S)-\eta(p+z/S)\}.
\]
We conclude that
\begin{equation}\label{eq:crown-min}
 2(|K|-A_0)\ge
 \begin{cases}
 z(G_S(z)-r_0),&X\ge0,\\
 zG_S(z)-Cr_0,&X<0 .
 \end{cases}
\end{equation}

\smallskip\noindent\emph{Minimization.}
If $X<0$ then $z>C$. On the interval from $C$ to $z$ the two branches
of $zG_S(z)$ have positive derivatives $p+2z/S$ and
$(1+\eta)T-\eta(p+2z/S)$. Replacing $z$ by $C$ gives a strict lower
bound. If $X\ge0$ then $S(r_0-p)\le z\le C$. The first expression in
\eqref{eq:crown-min} is strictly concave quadratic for $z\le S(T-p)$
and strictly increasing for $z\ge S(T-p)$. There are three candidates.

\begin{enumerate}
\item At $z=C$, the decreasing function $p+C/S$ and the strictly
increasing function $(1+\eta)T(S)-\eta(p+C/S)$ intersect at $S_*$.
The minimum is $C(T_*-r_0)$.
\item At $z=S(T-p)\le C$ one has $S\le S_*$. The expression
$S(T-p)(T-r_0)$ decreases strictly with $S$, so is at least
$C(T_*-r_0)$.
\item At $z=S(r_0-p)\le C$ we have $S\le S_0<3.37$ and
\[
 S(r_0-p)(1+\eta)(T-r_0)>C(0.4434-r_0)>C(T_*-r_0).
\]
\end{enumerate}
The strict inequalities used here are verified in
Section~\ref{sec:crown-check}. Equality forces $X=0$, $S=S_*$,
$r=T_*$. The inscribed polygon then has area $A_m$ and $Z_0$ lies on
$Z_{10}Q_*$. Strict enlargement of a full-dimensional compact convex
body increases its area. This proves the equality assertion.
\end{proof}

For fixed $\lambda$, the quantities $A_m$ increase strictly to
$A_\infty$. Indeed $D_m$ decreases strictly to $\delta$, so the right
side $T(S)$ in the root equation increases, moving $S_*$ to the left.
Write $\sigma=S_{*,\infty}$, $\tau=T_\infty(\beta,\sigma)$, and take
$\delta$ at $(\beta,\sigma)$. The expansion
$D_m=\delta+\delta^3/(12m^2)+O(m^{-4})$ and implicit differentiation
of \eqref{eq:crown-root} give
\begin{equation}\label{eq:crown-asym}
 A_\infty-A_m\sim\frac{\mathcal C}{m^2},\qquad
 \mathcal C=\frac{C}{2}
 \frac{C/\sigma^2}{C/\sigma^2+\partial_S T_\infty(\beta,\sigma)}
 \frac{\tau^2\delta^3}{6}>0 .
\end{equation}
In particular the denominator in this expression is strictly positive.

\section{Attainment and strict growth of the minima}\label{sec:crown-attain}

\begin{theorem}\label{thm:crown-attain}
For $0.9998\le\lambda\le1$ the unique minimum-area closed convex cover of
$\mathcal W_\infty$ containing $\lambda J_-$ in the fixed coordinates is
\[
 K_*=\operatorname{conv}(Q_*,Z_2,\ldots,Z_{10}),\qquad
 Q_*=(O-\beta T_*,T_*),\qquad T_*=T_\infty(\beta,S_*) .
\]
Its area is $A_\infty$ and it contains $\lambda K_0$.
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:crown-lower} it remains to establish containment
and coverage. Here $3.08<S_*<3.09$ and $0.4433<T_*<0.4434$.
Write $\Gamma_*=S_*-\beta$. The two upper faces of this decagon are
\[
 X+\beta Z\le O,\qquad -X+\Gamma_* Z\le S_*T_*-O .
\]
The other eight faces are rows $3$ through $10$ of
Table~\ref{tab:a14core}, with right sides multiplied by $\lambda$.
The upper left face passes through $Z_2$ and is implied by row $3$
below $Z_2$. Point $Z_0$ lies on the upper right face. For $Z_1$,
direct substitution gives
$O-x_{Z_1}-\beta y_{Z_1}\le S_*(T_*-y_{Z_1})$.
In fact the check uses only $S_*>3.08$, $T_*>0.443$ and
$\lambda\le1$. Thus $\lambda K_0\subseteq K_*$.

For any of our paths consider the polygon with vertices
$A,E,L,M,N,E',D$, where
$E=(\ell+R\tan(\delta/2))e(a)$ and $E'$ is its reflection.
It contains the path with the given $H,R$. For circular pieces this
uses the endpoint tangents. For the finite versions each additional
tangent cuts away part of the region between these two tangents.
No length normalization is applied to this auxiliary polygon.

\smallskip\noindent\emph{Tilted placement for $R\le T_*$.}
Rotate through $\pi-a$ and send $D$ to $Q_*$. The point $(X,Z)$ goes to
\[
 \bigl(O-\beta T_*-\cos a(X-d)-\sin a\,Z,\
 T_*+\sin a(X-d)-\cos a\,Z\bigr).
\]
The initial tangent $AE$ becomes a horizontal lower support at
$T_*-R\ge0$. Both upper faces pass through the image of $D$.
It suffices to test the two extreme rays $DA,DE'$ of the polygon
at $D$. The nontrivial inequalities are
\[
 \cos a\le\beta\sin a,\qquad
 \sin^2 a-\cos^2 a\le2\Gamma_*\sin a\cos a .
\]
Rows $3$ through $9$ hold strictly at all seven transformed vertices.
Section~\ref{sec:crown-check} gives the interval checks over the full
parameter ranges.

\smallskip\noindent\emph{Upright placement for $R\ge T_*$.}
Translate horizontally so that $N$ touches the upper right face.
Since $c<\beta s$ and $\beta\nu<\rho<\Gamma_*\nu$, the support in
direction $(1,\beta)$ is attained at $N$, and that in direction
$(-1,\Gamma_*)$ at $M$. The bottom support is at height zero.
For the two upper faces it remains to prove
\begin{equation}\label{eq:crown-upright}
 F_*=(d-x)+\beta Y-d/2+\Gamma_*y\le S_*T_* .
\end{equation}
Use stars on angles and direction parameters evaluated at
$(\beta,S_*)$, and put $\Delta=b_*-b$. Substituting
$\rho t=Rs-d/2-cu$ gives
\[
 \frac{s_*}{S_*}F_*
 =R\sin\Delta+u\cos\Delta+t(\rho_*\rho+\nu_*\nu)+c_*d/2 .
\]
The two directions are unit vectors. Subtracting
$1/2=\ell+u+t+R\delta$ and adding $R\delta_*$ yields
\[
 \begin{aligned}
 \frac{s_*}{S_*}F_*-\tfrac12+R\delta_*
 &\le R(\sin\Delta-\Delta)-u(1-\cos\Delta)\\
 &\quad+R\left(a_*-a+\frac{\cos a_*-\cos a}{\sin a}\right).
 \end{aligned}
\]
The last parenthesis is nonpositive by concavity of cosine.
From \eqref{eq:crown-rough}, $|\Delta|<0.1$. Since
$|\sin\Delta-\Delta|\le|\Delta|^3/6$,
$1-\cos\Delta\ge\Delta^2/3$ and $u>R/4$, the first line on the
right is nonpositive as well. Hence
\[
 \frac{s_*}{S_*}F_*\le\tfrac12-R\delta_*
 \le\tfrac12-T_*\delta_*=s_*T_* .
\]
This proves \eqref{eq:crown-upright}. The support for row $3$ is
also attained at $M$, as $\rho<\nu b_3/(-a_3)$. At this point $y>p$,
so the upper left face implies row $3$. The smallest translated
abscissa $O-(d-x+\beta Y)$ exceeds $x_{Z_9}$. Rows $4$ through $9$
have both normal components negative and follow from their validity
at $Z_9$. The two placements cover the full range of $R$.
\end{proof}

At $\lambda=1$ the root is $S_*=3.0867513920776\ldots$ and
$Q_*=(0.9360565855\ldots,0.4433716062\ldots)$.
If the three-segment search in Section~\ref{sec:a14} is accepted,
the decagon inherits that coverage by inclusion of $K_0$.

\subsection{Strict growth at every finite step}
\begin{theorem}\label{thm:crown-finite}
Fix $\lambda\in[0.9998,1]$. Let $a_m$ be the least area of a closed
convex body containing $\lambda J_-$ and covering $\mathcal W_m$.
Let $b_m$ be the corresponding minimum for simultaneous coverage of
$\mathcal W_1,\ldots,\mathcal W_m$. For every $m\ge1$,
\[
 A_m\le a_m\le b_m<A_{m+1}\le a_{m+1}.
\]
Both $a_m$ and $b_m$ equal $A_m+O(m^{-4})$. They increase strictly to
$A_\infty$, with
\[
 A_\infty-a_m\sim A_\infty-b_m\sim\mathcal C/m^2 ,
\]
where $\mathcal C$ is given by \eqref{eq:crown-asym}. The conclusions
also hold if $\lambda J_-$ is replaced throughout by $\lambda K_0$.
\end{theorem}

\begin{proof}
Minima exist. The fixed core contains a disk of positive radius, so
an upper bound on area bounds the distance of every point from the
center of that disk, by considering triangles with a diameter as base.
Apply compactness of uniformly bounded convex bodies in the Hausdorff
metric and continuity of area. For each fixed worm separately one can
take a convergent subsequence of its placements in a minimizing sequence,
so containment persists in the limit.

Put $E_m(\delta)=D_m(\delta)-\delta$ and $\varepsilon=0.00018$.
Replace $D_m$ in the definition of $T_m$ by
$\widetilde D_m=D_m-\varepsilon/m^4$, and denote the corresponding
root, height and area in \eqref{eq:crown-root}--\eqref{eq:crown-area}
by $\widehat S,\widehat T,\widehat A$. Since
$\delta=\arcsin c-\arcsin(c/2)>0.19$ and
$E_m'(\delta)=\tan^2(\delta/(2m))$, integration gives
\[
 D_m-D_{m+1}\ge
 \frac{\delta^3}{12}\left(\frac1{m^2}-\frac1{(m+1)^2}\right)
 \ge\frac{0.19^3}{16m^4}>\frac{\varepsilon}{m^4}.
\]
Here $\tan^2 x-x^2$ is increasing for the relevant positive $x$.
Thus $D_{m+1}<\widetilde D_m<D_m$, with the same derivative bounds
as in Section~\ref{sec:crown-check}. The new root lies strictly between
the neighboring roots and
\[
 A_m<\widehat A<A_{m+1},\qquad 0.443<\widehat T<0.4434 .
\]
The lower height bound follows from $m=1,\lambda=1$ since decreasing
$\lambda$ moves the intersection to smaller $S$ and increases its
height. As $C/S^2+T'(S)>0.017$ on the parameter range, the changes
in root, height and area are $O(m^{-4})$.

Use the decagon of Theorem~\ref{thm:crown-attain} with tip
$(O-\beta\widehat T,\widehat T)$. It contains $\lambda K_0$.
For $j\le m$ choose any path from $\mathcal W_j$ and use its enclosing
seven-vertex polygon. The tilted placement works when $R\le\widehat T$
and the upright one when $R\ge\widehat T$, provided we reestablish
\eqref{eq:crown-upright} for the latter. All auxiliary inequalities
were checked for the whole range
$\delta\le D_j\le2\tan(\delta/2)$ and heights in $[0.443,0.4434]$.

Use hats in place of stars and set $\Delta=\widehat b-b$. With
$1/2=\ell+u+t+RD_j(\delta)$ the same projection identity gives
\[
 \begin{aligned}
 \frac{\widehat s}{\widehat S}\widehat F-\tfrac12+
 R\widetilde D_m(\widehat\delta)
 &\le R\left[\sin\Delta-\Delta-\frac{u}{R}(1-\cos\Delta)\right.\\
 &\qquad\left.{}+E_m(\widehat\delta)-E_j(\delta)
                   -\frac{\varepsilon}{m^4}\right].
 \end{aligned}
\]
For $|\Delta|<0.1$, $1-\cos\Delta\ge0.49\Delta^2$. With $u/R>1/4$
the first line in brackets is at most $-0.1\Delta^2$.
Moreover $E_j(\delta)\ge E_m(\delta)$ and between $b$ and $\widehat b$
we have
\[
 \left|\frac{d\delta}{db}\right|
 =1-\frac{\sin b}{2\sin a}\le0.56,\qquad
 E_m'(\delta)\le\frac{\tan^2(\delta/2)}{m^2}<\frac{0.0144}{m^2}.
\]
The second bound follows from convexity of tangent and monotonicity
of $\delta$ in $b$. The entire bracket is therefore bounded by
\[
 -0.1\Delta^2+\frac{0.0081|\Delta|}{m^2}-\frac{0.00018}{m^4}
 \le\frac{0.0081^2/0.4-0.00018}{m^4}<0 .
\]
Since $R\ge\widehat T$ in this placement,
$\widehat F\le\widehat S\widehat T$. Thus $b_m\le\widehat A$.
The lower bound of Theorem~\ref{thm:crown-lower} applies to either core,
and \eqref{eq:crown-asym} completes the proof.
\end{proof}

The strict increases concern the stated three-parameter families with
a prescribed core. They do not imply strict increases for unrestricted
covers of all paths with a given segment count.

\section{Verification of the pointed-arc bounds}\label{sec:crown-check}

The accompanying \texttt{anc/CheckCrown.py} uses the Python standard
library. Run it with assertions enabled. The core data are computed
by rational line intersection and the shoelace formula. Subsequent
interval operations round outward to multiples of $10^{-29}$, using
integer square roots for radicals. Define
\[
 q=\frac{c\sin a-s\cos a}{1+c\cos a+s\sin a}=\tan(\delta/2).
\]
For $0<q<0.3$ the program encloses $\delta=2\arctan q$ using $24$
terms of the alternating series at each endpoint and the first omitted
term for the error. It also verifies $q<0.12$ over the parameter range.
Monotonicity of $\tan x/x$ yields simultaneous bounds for every $m$,
\[
 \delta\le D_m\le 2q,\qquad
 1\le dD_m/d\delta\le 1+q^2 .
\]
Writing $\xi=B-(1+B^2)/(2S)$ gives
\[
 \partial_\xi T_m=-2T_m^2s^2
 \left[\frac{dD_m}{d\delta}\left(1-\frac{s}{2\sin a}\right)-c\right].
\]
Multiplication by $(1+B^2)/(2S^2)$ or $1-B/S$ gives the respective
derivatives in $S$ and $B$. The checks give
$-0.005<\partial_S T_m<0$ and $-0.06<\partial_B T_m<0$.
For $B=\beta$ the two monotonicity tests in the area minimization are
\[
 (1+\eta)T'+\eta C/S^2>0,\qquad
 (T-p)(T-r_0)+ST'(2T-p-r_0)<0 .
\]
For the candidate $z=S(r_0-p)$ cancel one common factor of $\lambda$.
Since $S(r_0-p)(1+\eta)>C$ for $3\le S\le3.37$, the strict comparison
against $C(0.4434-r_0)$ is weakest at $\lambda=1$.
The root signs are checked at $3.08$ and $3.11$, with $3.09$ as a
sharper upper endpoint in the circular case.

The following subdivisions use closed intervals, including every
boundary. The scale $\lambda$ ranges over its entire interval.
\begin{center}
\begin{tabular}{lrrl}
\toprule
Routine & $B$ cells & $S$ cells & Additional parameters\\
\midrule
\texttt{check\_arc}&7&450&$H/R=1,1.03$\\
\texttt{check\_T}&15&180&Also $B=\beta$ for minimization\\
\texttt{fit}&7&150&$R=0.436,0.445$\\
\bottomrule
\end{tabular}
\end{center}
At fixed $B,S$, the ratios $u/R,t/R,y/R$ are affine in $H/R$.
For the placements, $H=(1/2-RD_m)/s$ and every vertex coordinate
is affine in $R$ at fixed $B,S,D_m$. The endpoint $0.445$ is used
only to bound this affine extension. The tip height is enclosed by
$[0.443,0.4434]$. In particular, the tilted placement tests the
linear inequalities of rows $3$ through $9$ at every vertex across
the entire parameter domain.

The following intervals enclose the expression $A_m$ in
\eqref{eq:crown-area}. For $m=\infty$ this is the exact minimum.
For $m=1$ it is a lower bound for the six-segment problem.
\begin{center}\small
\begin{tabular}{crrr}
\toprule
$m$ & $\lambda$ & Lower endpoint & Upper endpoint\\
\midrule
$1$ & $1$ & $0.24372291507577357$ & $0.24372291507577358$\\
$1$ & $0.99991$ & $0.24368507353624841$ & $0.24368507353624842$\\
$\infty$ & $1$ & $0.24377198754406967$ & $0.24377198754406968$\\
$\infty$ & $0.9998$ & $0.24368781974880026$ & $0.24368781974880027$\\
\bottomrule
\end{tabular}
\end{center}
For $\lambda=1$ the next intervals enclose \emph{both} minima $a_m,b_m$
from Theorem~\ref{thm:crown-finite} by rounding $A_m$ down and
$\widehat A$ up.
\begin{center}\small
\begin{tabular}{rrr}
\toprule
Segments & Lower endpoint & Upper endpoint\\
\midrule
$6$   & $0.24372291507577$ & $0.24373359768237$\\
$8$   & $0.24375980786108$ & $0.24376047348371$\\
$10$  & $0.24376658155176$ & $0.24376671296374$\\
$12$  & $0.24376894808770$ & $0.24376898965977$\\
$14$  & $0.24377004271059$ & $0.24377005973710$\\
$24$  & $0.24377150147514$ & $0.24377150253919$\\
$104$ & $0.24377196810309$ & $0.24377196810480$\\
\bottomrule
\end{tabular}
\end{center}
The program uses $60$ bisections of the root interval. Printed
floating-point approximations of $S_*$ are for orientation only.
All bounds for heights and areas use the integer interval endpoints.
For individual finite indices, \texttt{exact\_T} and \texttt{sequence}
use the first $12$ terms of the sine and cosine series at
$\delta/(2m)<0.13$, enclosing the remainder by the next term.
The routine \texttt{constant} brackets $\sigma$ separately and gives
$0.00004860224645624<\mathcal C<0.00004860224645625$ at $\lambda=1$.

\section*{Reproducibility and disclosure}
The source archive contains four stand-alone Python scripts under
\texttt{anc/}. Use Python 3.10 or later with assertions enabled.
No third-party modules are required. Run each script separately.
\texttt{CheckThin.py} verifies the nonagon weights and area.
\texttt{CheckGlobal16.py} verifies the interval bounds for parallel
sections. \texttt{CheckA14.py} verifies the short rotation and
extension obstructions and polygon areas. \texttt{CheckCrown.py}
checks the enclosures for the pointed paths. The scripts do not
replay the two large covering searches in Section~\ref{sec:a14}.

The author directed this project. OpenAI's ChatGPT generated most
of the mathematical arguments, search and verification programs,
and exposition across several sessions. The author has personally
checked and understood parts of the work. The proofs have not been
formalized, and this preprint has not been peer reviewed.

\end{document}